\documentclass[11pt,letterpaper,oneside]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,array,adjustbox,graphicx,xurl}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=TealBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,
 pdfauthor={Zibo Diao (Tsinghua University)},
 pdftitle={Four-Party Stabilizer States: Unique Factorization and a Filtering Gap}]{hyperref}
\usepackage{bookmark}
\usepackage{enumitem}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt}
\allowdisplaybreaks
\newsavebox{\formulabox}
\newcommand{\fitmath}[1]{%
  \sbox{\formulabox}{$\displaystyle #1$}%
  \ifdim\wd\formulabox>.91\linewidth
    \typeout{Wide display: \the\wd\formulabox\space at line \the\inputlineno}%
    \resizebox{.91\linewidth}{!}{\usebox{\formulabox}}%
  \else\usebox{\formulabox}\fi}
\newcommand{\result}[3]{\par\addvspace{7pt}\noindent%
  \hypertarget{#1#2}{\textbf{#1 #2}}{\normalfont\bfseries#3.}\enspace\ignorespaces}
\begin{document}
\pagenumbering{roman}
\thispagestyle{empty}
\pdfbookmark[0]{Title and abstract}{cover}
\begin{center}
\vspace*{0.36in}
{\LARGE\bfseries Four-Party Stabilizer States:\\[4pt] Unique Factorization and a Filtering Gap\par}
\vspace{1.1em}
{\large Zibo Diao\\[4pt]{\normalsize Tsinghua University}\par}
\vspace{1.25em}
{\large\bfseries Abstract\par}
\end{center}
\noindent
A party that holds several qubits may apply one operation to all of them, even across copies of a shared state. Which tensor factors can still be recovered after the registers have been regrouped? We show that every pure qubit stabilizer state shared by at most four labeled parties has a unique multiset of indecomposable factors under party-local Clifford operations. We classify the factors and give phase-free binary linear code representatives. On these states, party-local unitaries induce the same equivalence relation and cannot split a listed factor into arbitrary nontrivial pure states. Combined with the known five-cycle counterexample, this locates the first failure of Clifford factorization uniqueness at five parties.

\medskip
At local dimension \(2^k\), the list contains \((1+o(1))\,2^k/k\) indecomposable four-party classes in which every two-party marginal is maximally mixed. At every common placement, the classes have identical values in every ordinary spectral system on a full Euclidean flat. Yet for any two distinct classes and any \(t\geq 1\), a product of local linear maps applied to \(t\) copies of one has squared fidelity at most \(1-2^{-34}\) with \(t\) copies of the other after normalization. The bound allows singular maps and arbitrarily small nonzero success probabilities.

\medskip
For at most four parties with matching local dimensions and one-party support ranks, a fixed finite-dimensional catalyst, even a mixed one, cannot enable arbitrarily accurate product filtering between inequivalent stabilizer states if it must be returned uncorrelated. Our proofs combine the binary four-subspace problem, recovery of multiplicities from local operator spaces, and a truncation bound for reweighting pairwise independent variables.
\clearpage
\pagenumbering{arabic}
\section{Introduction}

Suppose four laboratories share two quantum states. Each laboratory can mix all the qubits in its possession, including qubits from different states. Can we recover the original indecomposable factors from the combined state? A positive answer gives a cancellation law. If two resources become equivalent after adjoining a common factor, then they were already equivalent before it was added.

We study these questions for pure qubit stabilizer states. The parties have fixed labels, and a party can hold arbitrarily many qubits. Tensor products group together the registers belonging to the same party. A party-local Clifford operation, abbreviated PLC, is a product of Clifford unitaries, one per party. A party-local unitary operation, abbreviated PLU, allows arbitrary unitaries at the parties. Neither operation may permute parties.

For three parties, Bravyi, Fattal, and Gottesman~\cite{bfg} proved that the building blocks are local pure qubits, Bell pairs, and three-party GHZ states. Englbrecht, Kraft, and Kraus~\cite{ekk} developed a description of PLC decomposition through simultaneous congruence of local commutation matrices. They established an infinite family of four-party indecomposables, classified four-party examples through ten qubits, and proved a PLU-to-PLC result for particular spiral graph states. Their work also raised questions about general binary decomposition uniqueness, the complete four-party list, and decompositions into factors not assumed to be stabilizer states.

The five-cycle example of Diao~\cite{diao} establishes that uniqueness can fail for qubits. This leaves a sharp question. Does uniqueness hold for four parties, regardless of the sizes of their registers? A second question concerns approximation. If two states have the same values under a large family of asymptotic monotones, can a single branch of local filtering convert one to the other with arbitrarily high fidelity?

Our answers use the same classification. At four parties, the multiplicities of the indecomposables survive arbitrary changes of local basis. Some of these multiplicities are invisible to every ordinary Euclidean spectral value. We show that even a filter that can discard almost all of the input probability cannot remove the distinction between two different perfect factors.

\subsection{Factorization and local equivalence}

Our first result is a complete classification through four parties. A phase-free binary linear code state is the uniform superposition

\[\fitmath{|C\rangle=|C|^{-1/2}\sum_{c\in C}|c\rangle}\]

over a binary linear subspace of tuples of local bit strings. Every pure stabilizer state on at most four parties is PLC equivalent to such a state.

After removing local pure qubits, the indecomposable factors belong to three families. The positive-defect family consists of four labeled types at each odd total qubit count at least three, and one additional type at each positive multiple of four. The homogeneous-chain family has three or six labeled types at total qubit count \(2m\), according to whether \(m\) is even or odd. The remaining family is indexed by powers \(h^a\) of monic irreducible binary polynomials of degree at least two, with \(4a\deg h\) qubits in total.

The multiset of PLC indecomposables is unique. We give a finite procedure for recovering its multiplicities from stabilizer generators, without claiming a particular running-time bound.

Moreover, for pure stabilizer states with corresponding local dimensions equal and at most four parties,

\[\fitmath{\psi\simeq_{\mathrm{PLU}}\phi
\quad\Longleftrightarrow\quad
\psi\simeq_{\mathrm{PLC}}\phi.}\]

Every indecomposable on our list remains indecomposable under PLU even when the proposed factors are arbitrary pure states. This last assertion is stronger than equivalence of the two relations on stabilizer states: the proposed factors need not have any stabilizer description.

For the boundary example from~\cite{diao}, let \(P\) be the five-cycle graph state, with one qubit per party. Let \(H_5\) consist of two layers of the same cycle, with each edge crossing between layers. Both states are indecomposable even against arbitrary pure-state PLU factorizations, but

\[\fitmath{P^{\otimes3}\simeq_{\mathrm{PLC}}P\otimes H_5.}\]

The four-party classification proves that the example uses the fewest possible parties. We include a proof of the five-party obstruction to make the boundary argument self-contained.

\subsection{Exponentially many classes with identical Euclidean spectral values}

Call a four-party state of equal local dimensions perfect if every two-party marginal is maximally mixed. We classify the indecomposable perfect stabilizer states exactly.

Let \(K=\mathbb F_2\). For a monic irreducible \(h\in K[z]\) of degree at least two and an integer \(a\ge1\), put

\[\fitmath{\mathcal R=K[z]/(h^a),\qquad
\lambda=z\bmod h^a,\qquad k=a\deg h.}\]

The representatives are

\[\fitmath{|A_{h,a}\rangle
=2^{-k}\sum_{x,y\in\mathcal R}
|x,y,x+y,x+\lambda y\rangle.}\]

There is one labeled class per such polynomial power. In particular, at local dimension \(2^k\), the exact number of indecomposable perfect classes is

\[\fitmath{\begin{aligned}
J_k&=\sum_{\substack{r\mid k\\r\ge2}} I_r,\\
I_r&=\frac1r\sum_{e\mid r}\mu(e)2^{r/e},
\end{aligned}}\]

where \(\mu\) is the Möbius function. Thus \(J_k=(1+o(1))2^k/k\).

The ordinary Euclidean spectral systems of~\cite{geometry} assign prices to tensors placed at points of a Euclidean space. These prices arise from multiplicative, additive quantities monotone under local linear restriction, with a compatibility requirement across finite sets of locations. The Gaussian cut theorem of~\cite{arithmetic} determines these prices for subgroup code tensors.

At every common placement of the four parties, all \(J_k\) representatives have identical prices in every ordinary spectral system on every full Euclidean flat. Both the quantification over spectral systems and the requirement that they be defined on the entire flat are important here.

Nevertheless, take any two distinct representatives \(A,B\) at the same \(k\). For every integer \(t\ge1\) and arbitrary complex linear maps

\[\fitmath{F_i:\mathbb C^{2^{kt}}\longrightarrow\mathbb C^{2^{kt}},
\qquad F=\bigotimes_{i=1}^4F_i,}\]

if \(FA^{\otimes t}\ne0\), then

\[\fitmath{\frac{|\langle B^{\otimes t},FA^{\otimes t}\rangle|^2}
{\|FA^{\otimes t}\|^2}
\le 1-2^{-34}.}\]

The local maps may be singular and may jointly process all copies held by their party. There is no lower bound on success probability. The bound is independent of both \(k\) and \(t\).

The first pair occurs at local dimension eight. Take the two irreducible cubics \(z^3+z+1\) and \(z^3+z^2+1\) with \(a=1\). Every one-party flattening has rank eight and every balanced flattening has rank sixty-four. The minimal polynomial of multiplication by \(\lambda\) distinguishes the two labeled factors. Taking \(t\) copies repeats each elementary divisor \(t\) times, so the distinction persists. The uniform fidelity bound above quantifies this obstruction without a catalyst.

\subsection{Fixed catalysts}

For pure stabilizer states \(A,B\) on at most four parties, suppose that corresponding local dimensions and corresponding one-party support ranks agree. Let \(C\) be any fixed finite-dimensional auxiliary density matrix, possibly mixed and correlated across the parties. We prove that a sequence of single-branch product filters can converge, after normalization, from \(A\otimes C\) to \(B\otimes C\) only if \(A\) and \(B\) are PLC equivalent.

The output must approach the product of the target and the original catalyst. Both the catalyst and its spaces are fixed throughout the sequence. We obtain no gap uniform over catalysts or powers. In fact, allowing the catalyst state to vary with the desired precision invalidates the assertion even when its dimension stays fixed.

\subsection{Proof ideas}

The stabilizer labels form a binary linear space with four maps to local symplectic spaces. Forgetting the symplectic forms gives an instance of the classical four-subspace problem~\cite{mz}. Its ordinary indecomposables can be analyzed using reflections~\cite{bgp} and pairs of idempotents.

A physical decomposition requires an additional condition on an ordinary direct sum. Its summands must be symplectically orthogonal at every party. We show how to meet this condition. On ordinary indecomposables of nonnegative defect, suitable alternating restrictions vanish. On negative-defect indecomposables, a characteristic-two correction removes the remaining alternating restriction without division by two. This gives a decomposition into canonical pairs of ordinary objects and their duals.

Arbitrary local unitaries need not preserve binary labels. We recover enough of the ordinary decomposition directly from the density matrix instead. Certain spaces of diagram morphisms can be computed by a tree recursion using projections and contractions of local operator spaces. We construct tree bases for all the required nonperfect indecomposables. The remaining perfect component has three-party reductions whose contractions expose matched Pauli bases.

For the filtering gap, we first round sufficiently accurate local-unitary transformations between perfect stabilizer states to exact Clifford transformations. We then control the positive parts of arbitrary local filters. In their local eigenbases, the source and a suitably rotated target induce distributions with the same pairwise independent marginals. A truncation argument for multiplicative reweighting shows that a filter approaching the target must leave the source close to its original state, up to local unitaries.

The fixed-catalyst argument has two further ingredients. We make the operator-space tests multiplicative in the presence of arbitrary mixed auxiliaries, including tests recovering the elementary divisors of the perfect component. We then use a finite-dimensional projective gradient flow to turn a filtering limit into an exact local-unitary equivalence with a common auxiliary state.

\subsection{Relation to earlier work and scope}
Rudd~\cite[Theorem~1.1]{rudd} proves a uniform rounding theorem for product unitaries on additive stabilizer states that are absolutely maximally entangled, for any even number of parties at least four. Its distance threshold implies the four-party unitary rounding bound in \hyperlink{Lemma11}{Lemma~11}. Rudd~\cite[Corollary~4.9]{rudd} also treats exact conversion by a nonzero product branch. We include a direct four-party rounding proof for completeness. The extra step for an approximate, possibly singular filter is Lemma 12. It controls how much a positive product reweighting can change the source when the output is close to a second perfect state. Together with the multiplicity calculation, this yields a bound independent of the number of copies.

Wang~\cite{wang} studies equivalence and CSS recognition with one local operation per physical qubit. Here a party may apply an entangling operation to its own qubits. Our classification applies to this grouping with labels held fixed. The ordinary four-subspace problem is classical~\cite{mz,bgp}. The spectral calculation uses the subgroup theorem of~\cite{arithmetic} and is confined to full Euclidean flats. We leave open whether all spectral points agree on the perfect family and whether decompositions into arbitrary pure factors are unique under PLU for all decomposable states on four parties.

\paragraph{Guide to the results.}
\hyperlink{Theorem1}{Theorem~1} gives the code form and the complete list. \hyperlink{Theorem2}{Theorems~2} and \hyperlink{Theorem3}{3} recover multiplicities under PLU and exclude splittings into unknown pure factors. \hyperlink{Theorem4}{Theorem~4} recalls the five-party obstruction~\cite{diao}. \hyperlink{Theorem5}{Theorem~5} and \hyperlink{Corollary1}{Corollary~1} describe the perfect family and its spectral values. \hyperlink{Theorem6}{Theorem~6} and \hyperlink{Corollary2}{Corollary~2} establish the uniform filtering gap. \hyperlink{Theorem7}{Theorem~7} treats a fixed catalyst. We finish with computations through ten qubits and small perfect examples.
\section{Stabilizer labels and binary codes}

\subsection{States and operations}

All Hilbert spaces and operator algebras are over \(\mathbb C\). Unless stated otherwise, linear spaces describing codes, labels, diagrams, and bilinear forms are over \(K=\mathbb F_2\).

There are \(p\ge1\) labeled parties. Party \(i\) holds \(n_i\ge0\) qubits, and \(N=\sum_i n_i\). For classification through four parties, we append zero-qubit parties as necessary.

Equivalence is up to a global phase and requires equal corresponding local dimensions. A PLC factorization chooses a partition \(n_i=n_i'+n_i''\) at every party and applies local Clifford unitaries to obtain a pure-state product on the two collections of registers. A PLU factorization allows arbitrary local unitary identifications

\[\fitmath{\mathcal H_i\simeq\mathcal H_i'\otimes\mathcal H_i''.}\]

A factor may be one-dimensional at some parties, but a factor one-dimensional at every party is the tensor unit and is not counted. Indecomposability means the absence of a factorization into two nonunit factors under the specified operations.

The phase-free Pauli label space at party \(i\) is

\[\fitmath{\begin{aligned}
S_i&=K^{n_i}\oplus(K^{n_i})^*,\\
\omega_i((x,z),(x',z'))&=z'(x)+z(x').
\end{aligned}}\]

We use \(X_x|u\rangle=|u+x\rangle\) and \(Z_z|u\rangle=(-1)^{z(u)}|u\rangle\). The Pauli group is generated by these operators and \(\mathrm i I\); its unitary normalizer is the Clifford group. Write \(P_a\) for a fixed Hermitian Pauli representative of label \(a\), with \(P_0=I\). The global commutator sign is \((-1)^{\omega(a,b)}\), where \(\omega=\bigoplus_i\omega_i\).

A pure stabilizer state is fixed by an abelian Pauli subgroup of order \(2^N\) not containing \(-I\). Its label map is injective, and its image is a Lagrangian subspace

\[\fitmath{L\le\bigoplus_i S_i,\qquad L=L^{\perp_\omega},
\qquad \dim L=N.}\]

Let \(S_a\) denote the signed stabilizer with label \(a\). For a set of parties \(A\), write \(L_A\) for the subspace of labels supported in \(A\), and \(n_A=\sum_{i\in A}n_i\). Then

\[\fitmath{\rho=2^{-N}\sum_{a\in L}S_a,\qquad
\operatorname{rank}\rho_A=2^{n_A-\dim L_A}.}\tag{1}\label{eq:1}\]

Indeed, the group average is the orthogonal projection onto the common fixed space. Only the identity has nonzero trace, so this projection has trace one. Taking a partial trace retains exactly the stabilizers supported in \(A\); their group average is a projection of rank \(2^{n_A-\dim L_A}\), and \(\rho_A\) is that projection divided by its rank.

The same argument works for arbitrary subsets of qubits. In particular, if a pure stabilizer state is a product across a partition of its qubits, both pure factors are stabilizer states.

\subsection{Symplectic transformations and local pure qubits}

Two choices of stabilizer signs for the same \(L\) differ by a character \(a\mapsto(-1)^{\ell(a)}\). Extend the linear functional \(\ell\) to the entire label space. Nondegeneracy gives \(\ell(a)=\omega(b,a)\) for some \(b\). Conjugating by \(P_b\), itself a product over parties, corrects the signs.

Every local symplectic isomorphism lifts to a local Clifford. For completeness, the transvection

\[\fitmath{v\longmapsto v+\omega(v,a)a}\]

is implemented by \((I+\mathrm iP_a)/\sqrt2\). Two vectors pairing to one can be exchanged using the transvection along their sum. For two distinct nonzero orthogonal vectors, first choose an intermediate vector pairing to one with both.

After fixing a first symplectic basis vector \(e\), two candidates \(v,w\) for its partner can be related while fixing \(e\). If they pair to one, use the transvection along \(v+w\). If they are distinct and pair to zero, first apply the transvection along \(e\). Induction on the orthogonal complement of the resulting symplectic plane proves generation by transvections.

The number of removable pure qubits at party \(i\) is exactly

\[\fitmath{\ell_i=\dim(L\cap S_i).}\]

Extend a basis of this isotropic subspace to a local symplectic basis and turn its elements into independent \(Z\) stabilizers. Multiplication by these stabilizers removes the corresponding coordinates from the remaining generators. Formula \eqref{eq:1} gives one-party rank \(2^{n_i-\ell_i}\), excluding any further pure qubits.

The numbers \(\ell_i\) are additive under grouped tensor products. Except where noted, we henceforth remove these qubits and reuse \(n_i,N,S_i\) for the remaining system. We then have

\[\fitmath{L\cap S_i=0,\qquad \pi_iL=S_i.}\tag{2}\label{eq:2}\]

The second identity follows from \((\pi_iL)^{\perp_{\omega_i}}=L\cap S_i\).

Keeping the local dimensions is essential. Before removing pure qubits, the pullback of \(\omega_i\) to \(L\) has rank \(2(n_i-\ell_i)\), since the radical of the restricted form on \(\pi_iL\) is \(L\cap S_i\). For example, with

\[\fitmath{J=\begin{pmatrix}0&1\\1&0\end{pmatrix},}\]

the four alternating matrices \((J\oplus J,J\oplus J,0,0)\) sum to zero. Their horizontal concatenation has rank four, and their ranks sum to eight. Nevertheless, they cannot be realized with one qubit per party: the first two individual ranks are already four.

\subsection{Ordinary diagrams and their duals}

Consider an outward four-arm linear diagram

\[\fitmath{X=(V;f_i:V\longrightarrow W_i)_{i=1}^4.}\]

A morphism consists of a center map and four endpoint maps commuting with the arm maps. Direct sums are taken at every space. We call an indecomposable for this direct sum an ordinary indecomposable.

When the source arms are surjective, a center map \(a:V_X\to V_Y\) induces a morphism exactly when

\[\fitmath{a(\ker f_i^X)\subseteq\ker f_i^Y}\]

for every \(i\). The endpoint maps are then uniquely determined.

Use the dimension parameters

\[\fitmath{n=\dim V,\qquad w_i=\dim W_i,\qquad
s=\sum_iw_i,\qquad \partial X=2n-s.}\]

We call \(\partial X\) the defect. A diagram has full support if its combined map \(f=(f_i)_i\) is injective, all its arms are surjective, and \(f(V)\cap W_i=0\) for every \(i\).

Identify a full-support diagram with its code \(C=f(V)\le\bigoplus_iW_i\). Define \(X^\vee\) to have center \(C^\perp\le\bigoplus_iW_i^*\), using the evaluation pairing, and the four coordinate projections as arms.

The annihilator of \(\pi_iC\) in \(W_i^*\) is \(C^\perp\cap W_i^*\). The annihilator of \(\pi_iC^\perp\) in \(W_i\) is \(C\cap W_i\). Thus \(X^\vee\) also has full support. Dualizing endpoint maps reverses morphisms, and

\[\fitmath{(X^\vee)^\vee\simeq X,\qquad
\partial X^\vee=-\partial X.}\]

Duality preserves direct sums and indecomposability. Each full-support condition passes to ordinary direct summands.

The code state of \(X\) is

\[\fitmath{|C_X\rangle
=2^{-n/2}\sum_{v\in V}
\bigotimes_{i=1}^4|f_i(v)\rangle.}\tag{3}\label{eq:3}\]

Its translation stabilizers have labels \(C\), and its phase stabilizers have labels \(C^\perp\). Its label diagram is therefore

\[\fitmath{\mathbb H(X)=X\oplus X^\vee,}\]

with endpoint symplectic forms

\[\fitmath{\omega((u,\xi),(v,\eta))=\eta(u)+\xi(v).}\]

Endpoint basis changes are implemented by invertible binary relabelings. Applying Hadamard gates to all qubits interchanges a code and its dual.

Conversely, a stabilizer state satisfying \eqref{eq:2} gives a full-support diagram

\[\fitmath{M=(L;f_i:L\to S_i),\qquad f_i=\pi_i|_L.}\]

It has defect zero. The endpoint symplectic forms induce an ordinary diagram isomorphism \(M\to M^\vee\), because \(L\) is its own symplectic orthogonal complement.

There are two different direct-sum notions here. An ordinary diagram decomposition imposes no orthogonality condition. A physical PLC decomposition corresponds to a diagram decomposition into locally nondegenerate, mutually symplectically orthogonal blocks.

To see the converse direction of this correspondence, suppose such orthogonal blocks are given. Each center block is isotropic and hence has dimension at most half the total dimension of its endpoint blocks. The overall dimension reaches half, so every block reaches half. Adapted local symplectic bases, Clifford lifting, and sign correction then realize the physical product.

Ordinary uniqueness alone consequently does not prove physical uniqueness.

\section{The ordinary four-arm problem}

We give the binary classification needed below. The general four-subspace problem and reflection methods have classical treatments in~\cite{mz} and~\cite{bgp}.

\subsection{Ordinary decomposition and reflections}

\result{Lemma}{1}{}Every finite-dimensional linear diagram has a unique multiset of ordinary indecomposable direct summands, up to isomorphism.

\par\smallskip\noindent\emph{Proof.}\enspace Existence follows by induction on total dimension. If \(X\) is indecomposable and \(a\) is an endomorphism, then for sufficiently large \(r\) the pointwise decomposition

\[\fitmath{X=\ker a^r\oplus\operatorname{im}a^r}\]

is a diagram decomposition. Thus \(a\) is either invertible or nilpotent.

If two noninvertible endomorphisms had invertible sum, left multiplication by the inverse of their sum would express the identity as a sum of two noninvertible endomorphisms. This is impossible because the difference between the identity and a nilpotent is invertible. Induction shows that a finite sum of noninvertible endomorphisms is noninvertible.

Suppose \(X\) is a summand of \(\bigoplus_jY_j\), with all \(Y_j\) indecomposable. Expressing \(1_X\) as a sum of composites through the \(Y_j\), some composite must be invertible. The corresponding map \(X\to Y_j\) has a left inverse, and is an isomorphism by indecomposability of \(Y_j\).

When comparing two decompositions, the first summand of one can therefore replace an isomorphic summand of the other: the projection onto that summand is an isomorphism, so the remaining summands still form a complement. Induction on the quotient proves uniqueness.

At a source of an oriented diagram, reflection replaces its space by the cokernel of the combined map to the neighboring spaces and reverses the incident arrows. The new arrows are the natural maps into this cokernel. When the original combined map is injective, reflection at the resulting sink, using the kernel of the incoming combined map, reverses the operation.

Naturality of kernels and cokernels gives mutually inverse operations on the relevant objects and morphisms. The necessary injectivity and surjectivity conditions pass to direct summands. Hence reversible reflections preserve indecomposability and morphism spaces.

If the combined map at a source of an indecomposable is not injective, its kernel splits off as a source-supported summand. The entire diagram must then be the one-dimensional simple object at that source. The dual assertion holds at a sink.

Fix the reflection order consisting of the center source followed by the four endpoint sources in a fixed order. A complete round transforms the dimensions by

\[\fitmath{n'=s-n=n-\partial X,\qquad
w_i'=n'-w_i,\qquad
\partial X'=\partial X.}\]

If reflection stops at the center, the round began with the center simple \((1;0,0,0,0)\), of defect two. If it stops at a leaf, the center has dimension zero at that instant. Reversing the earlier leaf reflections and the center reflection shows that the round began with a single-arm diagram of dimensions \((1;1,0,0,0)\), up to the position of the arm. Its defect is one.

Nonpositive-defect indecomposables never stop. Positive-defect indecomposables must stop, since each complete round strictly decreases the center dimension.

\result{Lemma}{2}{}If \(X,Y\) are ordinary indecomposables, then

\[\fitmath{\partial X>0,\quad\partial Y\le0
\quad\Longrightarrow\quad
\operatorname{Hom}(X,Y)=0.}\tag{4}\label{eq:4}\]

For two positive-defect indecomposables, the same vanishing holds if \(X\) stops before \(Y\). Every positive-defect indecomposable has endomorphism ring \(K\).

\par\smallskip\noindent\emph{Proof.}\enspace Reflect the two diagrams together until \(X\) stops. At that instant \(X\) is the simple object at the current source. The combined map of \(Y\) at that source remains injective. The morphism equations force any map from \(X\) to \(Y\) to vanish. All preceding reflections preserve morphism spaces.

Reflecting \(X\) alone to its stopping simple gives its endomorphism ring.

\subsection{Positive and negative defect}

A reverse round reflects the four endpoint sinks and then the center sink. Its dimension transformation is

\[\fitmath{n_{\mathrm{new}}=n+\partial X,\qquad
w_{i,\mathrm{new}}=n-w_i.}\]

Starting at either stopping diagram, reverse rounds can be repeated indefinitely. Failure at an endpoint sink would force an endpoint simple, contrary to the nonzero center. Failure at the center sink after reversing the leaves would force a center simple and hence \(w_i=n\) at all four preceding endpoints, contrary to positive defect.

An outward indecomposable with a nonzero kernel of its combined map splits off a center simple. A nonsurjective arm splits off an endpoint simple. If a center vector has nonzero image supported at just one endpoint, choose a functional on that endpoint taking value one on the image. Its kernel and the center preimage of its kernel provide complements splitting off a single-arm diagram.

The stopping diagrams themselves are not full-support diagrams, but all their positive reverse iterates are. The full-support positive-defect list is therefore as follows.

\par\noindent\(\bullet\)\enspace Defect two: \(n=2k+1\) and all four \(w_i=k\), for \(k\ge1\). There is one type for each \(k\).\par
\par\noindent\(\bullet\)\enspace Defect one: for every odd \(s\ge3\), there are four types, specified by the exceptional endpoint. If \(s=4k+1\), with \(k\ge1\), its dimension is \(k+1\) and the other dimensions are \(k\). If \(s=4k+3\), with \(k\ge0\), its dimension is \(k\) and the others are \(k+1\).\par

The full-support negative-defect indecomposables are exactly their duals.

\subsection{Complementary coordinates at defect zero}

Call a diagram semistable if it has defect zero and every subdiagram has nonpositive defect. A defect-zero indecomposable is semistable: otherwise a positive-defect indecomposable summand of a subdiagram would give a nonzero morphism forbidden by Lemma 2.

\result{Lemma}{3}{}The endpoints of any defect-zero ordinary indecomposable can be paired so that the combined maps to both pairs are isomorphisms.

\par\smallskip\noindent\emph{Proof.}\enspace The kernel and image of a morphism between semistable objects have nonpositive defect, and their defects add to zero. Both therefore have defect zero and are semistable. The cokernel also has defect zero. Every subobject of the cokernel has a preimage in the target with the same defect, so the cokernel is semistable.

Consequently these objects admit finite composition series, obtained by induction on dimension within the semistable category.

Consider a simple object in this category. If a nonzero center vector is supported at at most two endpoints, the subdiagram generated by it has nonnegative defect. It must have precisely two supporting endpoints and must be the entire simple object. Denote this object by \(S_{ij}\), where the center and endpoints \(i,j\) are one-dimensional, the corresponding maps are isomorphisms, and the other endpoints are zero.

For every other simple object, the map to any pair of endpoints is injective. The dimensions of two complementary endpoint pairs sum to twice the center dimension. Thus every such combined map is an isomorphism, and all four endpoint dimensions equal half the center dimension.

Group the simple objects into four classes:

\[\fitmath{\{S_{12},S_{34}\},\quad
\{S_{13},S_{24}\},\quad
\{S_{14},S_{23}\},}\]

and the class of all remaining simples.

Different classes have no nonzero morphisms between their simples. We must also exclude nonsplit extensions between different classes.

For \(X=(V;f_i:V\to W_i)\) and \(Y=(V';g_i:V'\to W_i')\), consider the linear map

\[\fitmath{\Delta_{X,Y}:(a,(b_i)_i)
\longmapsto(g_i a-b_if_i)_i}\tag{5}\label{eq:5}\]

from the space of center and endpoint maps to \(\bigoplus_i\operatorname{Hom}_K(V,W_i')\). Its kernel is \(\operatorname{Hom}(X,Y)\).

Write \(n,m\) for the center dimensions and \(w_i,u_i\) for the endpoint dimensions. For \(\partial Y=0\), the domain dimension minus the codomain dimension in \eqref{eq:5} is

\[\fitmath{\chi(X,Y)=\sum_iw_iu_i-nm.}\]

For simples in different classes this is zero. Two different two-element support classes intersect at one endpoint, and for a simple in the fourth class any two endpoint dimensions sum to the center dimension.

By additivity along composition series, \(\chi=0\) also for semistable objects whose composition factors belong to disjoint classes. Their morphism space vanishes: a nonzero image would have a simple composition factor occurring on both sides. Thus \eqref{eq:5} is surjective for these pairs.

In pointwise split coordinates for a short exact sequence with subobject \(Y\) and quotient \(X\), changing the linear sections changes the off-diagonal arrow blocks by the image of \eqref{eq:5}. Surjectivity removes all such blocks between disjoint classes. Inductively along a composition series, when adding a simple quotient, group the preceding subobject by class and remove its extension blocks into all other classes. An indecomposable can therefore contain composition factors from just one class.

For the class \(\{S_{12},S_{34}\}\), choose the pairing \(13|24\); for the other two two-element support classes, choose a crossing pairing in the same way. For the fourth class, any complementary pairing works. The two combined maps are isomorphisms on every simple factor, and hence on the entire diagram.

\subsection{Two idempotents}

Use a pairing from \hyperlink{Lemma3}{Lemma~3}, written temporarily as \(12|34\). The identifications

\[\fitmath{V\simeq W_1\oplus W_2\simeq W_3\oplus W_4}\]

give idempotents \(E,F\) projecting onto the respective first components. The endpoints can be taken to be the images of \(E,I-E,F,I-F\), with those projections as arm maps.

A morphism is precisely a center map intertwining both idempotents: preserving the two kernels for each pair of projections is equivalent to preserving the corresponding two summands. Under this identification, ordinary duality sends \((E,F)\) to \((E^{\mathsf T},F^{\mathsf T})\). Indeed, the two pairs of functionals in a dual codeword must have equal pullbacks to \(V\), so both pairs are parametrized by the same \(V^*\).

Put

\[\fitmath{Q=E+F,\qquad T=Q^2,\qquad G=EF+FE.}\]

Idempotence and characteristic two give

\[\fitmath{\begin{aligned}
[T,E]&=[T,F]=0,\\
G&=Q+Q^2,\qquad EG+GE=G,\\
G^2&=T(I+T).
\end{aligned}}\]

The primary decomposition of \(T\) is preserved by \(E,F\). Indecomposability therefore forces the minimal polynomial of \(T\) to have just one irreducible factor.

We recall the elementary-divisor fact used here. For a linear operator \(R\), make \(V\) a \(K[z]\)-module by letting \(z\) act as \(R\). It has presentation \(\operatorname{coker}(zI-R)\). Euclidean row and column operations over \(K[z]\) yield a diagonal presentation: if a proposed pivot does not divide another entry, row and column additions followed by division reduce the pivot degree. Successive pivots can thus be chosen to divide the remaining entries. Splitting diagonal entries into coprime powers gives the elementary divisors. An indecomposable operator corresponds exactly to \(K[z]/(h^a)\) for a monic irreducible \(h\), since this ring is local and has no nontrivial idempotents. The multiplicities can also be recovered from the dimensions of \(\ker h(R)^j\).

\subsection{Homogeneous chains}

If \(I+T\) is nilpotent, reversing the coordinate order of the second pair replaces \(F\) by \(I+F\) and reduces to nilpotent \(T\). This is a choice of coordinates for analysis, not a physical permutation of party labels.

Suppose \(T\) is nilpotent. Define

\[\fitmath{S=Q(I+Q)^{-1}=G(I+T)^{-1}.}\]

This is nilpotent, and the identities above imply

\[\fitmath{ES+SE=S,\qquad
F=(I+S)E(I+S)^{-1}.}\tag{6}\label{eq:6}\]

Thus \(S\) exchanges the two eigenspaces of \(E\), which we call grades zero and one. Conversely, given a nilpotent \(S\) exchanging the grades, the second equation of \eqref{eq:6} gives

\[\fitmath{E+F=(ES+SE)(I+S)^{-1}=S(I+S)^{-1}.}\]

It recovers the same \(S\). Morphisms and direct decompositions can equivalently be described using \(E,S\).

There is a Jordan-chain decomposition with homogeneous vectors. For every \(j\ge1\), choose homogeneous representatives of a basis of

\[\fitmath{\frac{\ker S\cap\operatorname{im}S^{j-1}}
{\ker S\cap\operatorname{im}S^j}.}\]

Lift each representative by \(j-1\) applications of \(S\), keeping the required homogeneous component of a preimage at each stage. The chain endpoints form a basis of \(\ker S\). In any proposed linear relation among the chain vectors, applying the largest distance to an endpoint appearing in the relation gives a nontrivial dependence among those endpoints. The vectors are therefore independent.

For

\[\fitmath{d_j=\dim(\ker S\cap\operatorname{im}S^{j-1})
=\operatorname{rank}S^{j-1}-\operatorname{rank}S^j,}\]

their number is

\[\fitmath{\sum_{j\ge1}j(d_j-d_{j+1})
=\sum_{j\ge1}d_j=\dim V.}\]

Each chain is invariant under \(E,S\), hence under \(E,F\). An indecomposable consists of a single chain.

Conversely, take a basis \(e_1,\ldots,e_m\) with

\[\fitmath{Se_j=e_{j+1}\quad(j<m),\qquad Se_m=0.}\]

Let the eigenvalues of \(E\) on this basis alternate between zero and one, beginning with \(c\in\{0,1\}\), and define \(F\) by \eqref{eq:6}. A single nilpotent Jordan block admits no nontrivial invariant direct decomposition, so this diagram is indecomposable.

Isomorphism preserves the grade of \(V/SV\). Duality reverses the chain. For even \(m\), the two initial grades are dual; for odd \(m\), each is self-dual.

The tail filtration has alternating composition factors \(S_{13},S_{24}\) in these coordinates, since \(E=F\) on each one-dimensional quotient. For each of the three complementary support classes of \hyperlink{Lemma3}{Lemma~3}, fix one endpoint order in which the class reads \(\{S_{13},S_{24}\}\). In this order the prescribed pairing \(12|34\) works. On a simple subobject in this class, \(T\) has eigenvalue zero, so the single-primary-factor condition forces \(T\) to be nilpotent. Using one fixed order per class avoids both omissions and duplication. Different classes are distinguished by their composition factors.

\subsection{Irreducible polynomial powers}

It remains to consider invertible \(T\) and \(I+T\). A nonzero vector killed by a pair of endpoint projections from different coordinate pairs would be a common eigenvector of \(E,F\). Its \(T\)-eigenvalue would be zero or one, a contradiction.

Consequently all six pair projections are injective. Complementary dimensions make them isomorphisms, and every endpoint has the same dimension \(k\). A homogeneous chain cannot have this property, because its last vector is supported on just two endpoints. For the current family we can always use the original label order.

Take the first two endpoints as coordinates. Both coefficient matrices of the third arm are invertible, so basis changes make this arm \(x+y\). The coefficient of \(x\) in the fourth arm is invertible, so another endpoint basis change gives the form

\[\fitmath{(x,y)\longmapsto (x,y,x+y,x+\Lambda y),
\qquad x,y\in K^k,}\tag{7}\label{eq:7}\]

where \(\Lambda\) and \(I+\Lambda\) are invertible.

The first two arms force the center map of a morphism between two such diagrams to be block diagonal. The third forces the two blocks to coincide. The fourth requires precisely

\[\fitmath{A\Lambda=\Lambda' A.}\]

Conversely every such \(A\) induces a morphism. Ordinary isomorphism is thus similarity of \(\Lambda\), and the indecomposable parameters are

\[\fitmath{h(z)^a,\qquad h\text{ monic irreducible},\qquad
\deg h\ge2,\quad a\ge1,\quad a\deg h=k.}\]

The degree condition excludes the eigenvalues zero and one.

For later use, the idempotent coordinates in \eqref{eq:7} satisfy

\[\fitmath{\begin{aligned}
R&=(I+\Lambda)^{-1},\\
F(x,y)&=(\Lambda R(x+y),R(x+y)),\\
(E+F)^2&=R\oplus R.
\end{aligned}}\tag{8}\label{eq:8}\]

In particular, parametrizing by \(T|_{\operatorname{im}E}\) would give \(R\), not \(\Lambda\).

All these ordinary diagrams are self-dual. The dual code has coordinates

\[\fitmath{(u+v,u+\Lambda^{\mathsf T}v,u,v).}\]

Put \(D=\Lambda^{\mathsf T}\), \(x=D(u+v)\), and \(y=u+Dv\). Then

\[\fitmath{x+y=(I+D)u,\qquad x+Dy=D(I+D)v.}\]

The endpoint changes \(D,I+D,D(I+D)\) on the first, third, and fourth endpoints give \eqref{eq:7} with parameter \(D\). Transposition preserves the dimensions of the kernels of all polynomial powers, hence preserves elementary divisors.

\section{From ordinary summands to physical factors}

The next two lemmas address the obstruction to interpreting ordinary direct sums as tensor products.

For a bilinear form \(D\), use the convention \((Du)(v)=D(u,v)\), and write \(f^*D\) for its pullback. Alternating means \(D(u,u)=0\) for every \(u\). In characteristic two, symmetry alone does not imply alternation.

\subsection{Vanishing of restrictions}

\result{Lemma}{4}{}Let \(X=(V;f_i:V\to W_i)\) be a full-support ordinary indecomposable of nonnegative defect. Suppose alternating forms \(D_i\) on \(W_i\), possibly degenerate, satisfy

\[\fitmath{\sum_i f_i^*D_i=0.}\]

Then every \(D_i\) vanishes. For positive defect, the assertion holds for arbitrary bilinear forms.

\par\smallskip\noindent\emph{Proof.}\enspace In positive defect, the pullback identity means exactly that the endpoint maps \(D_i:W_i\to W_i^*\) send the code into its annihilator. They therefore define a morphism \(X\to X^\vee\), which vanishes by Lemma 2.

Suppose the defect is zero. Choose complementary coordinates as in \hyperlink{Lemma3}{Lemma~3} and put

\[\fitmath{D=f_1^*D_1+f_2^*D_2
=f_3^*D_3+f_4^*D_4.}\]

The form \(D\) is alternating, and both \(E,F\) are self-adjoint for \(D\), even when \(D\) is degenerate.

In the chain case, \(S\) is a polynomial in \(Q\), so is self-adjoint. For a chain generator \(v\),

\[\fitmath{D(v,S^{2j}v)=D(S^jv,S^jv)=0.}\]

For odd powers, \(v\) and \(S^{2j+1}v\) have opposite grades. The grades are orthogonal because \(E\) is self-adjoint. Thus all these pairings vanish, and self-adjointness gives \(D=0\) on the entire chain.

In the irreducible-power case, \eqref{eq:8} implies that \(T\) is cyclic on each grade. Indeed, \(R\) and \(\Lambda\) are polynomials in each other, since their relevant inverses can be expressed using the Cayley–Hamilton identity. For a cyclic vector \(v\) in either grade,

\[\fitmath{\begin{aligned}
D(v,T^{2j}v)&=D(T^jv,T^jv)=0,\\
D(v,T^{2j+1}v)&=D(QT^jv,QT^jv)=0.
\end{aligned}}\]

Both grade restrictions vanish, and the grades are orthogonal. Again \(D=0\).

Finally, restrict this zero form to each summand of the two complementary coordinate decompositions. The four endpoint forms vanish individually.

\subsection{A characteristic-two correction}

The direction of \hyperlink{Lemma2}{Lemma~2} does not give the preceding vanishing assertion for negative defect. We instead prove that a suitable change of complement removes any alternating restriction there.

\result{Lemma}{5}{}Let \(Y=(V;f_i:V\to W_i)\) be a full-support ordinary indecomposable with \(\partial Y<0\). Suppose alternating forms \(D_i\) satisfy \(\sum_i f_i^*D_i=0\). There are bilinear forms \(A_i\) such that

\[\fitmath{A_i+A_i^{\mathsf T}=D_i,\qquad
\sum_i f_i^*A_i=0.}\tag{9}\label{eq:9}\]

\par\smallskip\noindent\emph{Proof.}\enspace Take \(A_i^0\) to be a strictly upper triangular part of \(D_i\) in chosen bases. Then

\[\fitmath{R=\sum_i f_i^*A_i^0}\]

is symmetric, possibly with nonzero diagonal. It suffices to prove that pullbacks of endpoint symmetric forms span all symmetric forms on \(V\).

Let

\[\fitmath{U_i=f_i^{\mathsf T}(W_i^*)\le V^*,\qquad K_i=\ker f_i,}\]

and consider the quotient diagram

\[\fitmath{Z=(V^*;V^*\to V^*/U_i).}\]

Its endomorphisms preserve all \(U_i\). Transposition identifies its endomorphism ring with the opposite ring of the endomorphism ring of \(Y\), since \(U_i\) is the annihilator of \(K_i\). Thus \(Z\) is indecomposable: a nontrivial idempotent would give one on \(Y\). Moreover,

\[\fitmath{\partial Z=2n-\sum_i(n-w_i)=-\partial Y>0.}\]

A bilinear form on \(V^*\) vanishing on every \(U_i\times U_i\) defines a map \(V^*\to V\) sending \(U_i\) into \(K_i\). It therefore induces a morphism \(Z\to Y\). \hyperlink{Lemma2}{Lemma~2} forces the form to vanish.

Now let \(\ell\) be a functional on the space of symmetric forms on \(V\), annihilating all endpoint pullbacks. Define

\[\fitmath{q(x)=\ell(x\otimes x),\qquad x\in V^*.}\]

This function vanishes on every \(U_i\). Its polarization is a bilinear form vanishing on all \(U_i\times U_i\), and hence is identically zero by the preceding paragraph. Thus \(q\) is additive. The \(U_i\) span \(V^*\), because the combined arm map is injective, so \(q=0\).

The tensors \(x\otimes x\) span the space of symmetric matrices. In particular, the off-diagonal symmetric terms are obtained from

\[\fitmath{(x+y)\otimes(x+y)+x\otimes x+y\otimes y.}\]

Consequently \(\ell=0\), proving the required spanning assertion.

Write \(R\) as a sum of pullbacks of symmetric endpoint forms and add those forms to the \(A_i^0\). This cancels \(R\) while preserving their symmetrizations, giving \eqref{eq:9}.

The symmetric spaces in this proof are the transpose-fixed subspaces of the tensor squares, not the quotients defining symmetric powers. No division by two is involved.

\subsection{The physical decomposition theorem}

\result{Theorem}{1}{}Every pure stabilizer state on at most four parties is PLC equivalent to a phase-free binary linear code state. After removing the local pure qubits, its symplectic label diagram has an orthogonal decomposition

\[\fitmath{M\simeq_\omega\bigoplus_\nu\mathbb H(X_\nu),}\]

where the \(X_\nu\) are full-support ordinary indecomposables. Each \(\mathbb H(X_\nu)\) is PLC indecomposable. The physical multiset is unique, with ordinary isomorphism and duality identifying exactly the parameters for the same physical factor.

\par\smallskip\noindent\emph{Proof.}\enspace First decompose \(M\) as an ordinary diagram. Its summands have full support. Since \(\partial M=0\), any nonzero \(M\) has an indecomposable summand \(X\) of nonnegative defect.

Write \(X_i\le S_i\) for its endpoint spaces. The restrictions of the local symplectic forms to \(X_i\) have zero sum of pullbacks, because the center lies in \(L\). \hyperlink{Lemma4}{Lemma~4} shows that every restriction vanishes.

Compose the isomorphism \(M\to M^\vee\) induced by the local forms with the projection onto \(X^\vee\). This gives a split surjection

\[\fitmath{M\longrightarrow X^\vee.}\]

Expand a right inverse in the ordinary indecomposable summands of \(M\). By the endomorphism argument of \hyperlink{Lemma1}{Lemma~1}, there is a summand \(Y\) whose component map to \(X^\vee\) is an isomorphism. It cannot be the selected copy of \(X\), because the restrictions to \(X_i\) vanish.

The cross pairings between \(X_i\) and \(Y_i\) are therefore perfect. In particular, \(X_i\oplus Y_i\) is nondegenerate. Its selected center \(V_X\oplus V_Y\) is isotropic of dimension

\[\fitmath{\dim V_X+\dim V_Y
=n_X+(s_X-n_X)=s_X,}\]

which is half the total dimension of these endpoint blocks. It is Lagrangian inside them.

If \(Y\) has defect zero, its endpoint restrictions also vanish by Lemma 4. Otherwise \(\partial Y<0\). Use the perfect cross pairings to identify \(X\) with \(Y^\vee\). At each endpoint use coordinates \(W_i^*\oplus W_i\), where the form is the standard cross pairing plus an alternating form \(D_i\) on the second component.

Choose \(A_i\) from \hyperlink{Lemma5}{Lemma~5} and replace the second summand by the graph

\[\fitmath{u\longmapsto(A_i u,u).}\]

The second equation of \eqref{eq:9} means that the graph correction maps the center code of \(Y\) into its annihilator, so the selected center diagram is unchanged. The first equation makes the restriction to the new complement zero. The cross pairing remains perfect.

This is a change of complement, not an assertion that an arbitrary shear preserves the original symplectic form. We have obtained a standard block \(\mathbb H(X)\).

It remains to show that this is an orthogonal summand of the whole physical diagram. At each endpoint project onto \(X_i\oplus Y_i\) along its symplectic orthogonal complement, and let \(p\) be the combined projection. For \(a\in L\) and \(b\) in the selected center,

\[\fitmath{\omega(pa,b)=\omega(a,b)=0.}\]

Since the selected center is Lagrangian in the selected endpoint blocks, \(pa\) belongs to that center. Thus \(a-pa\) still belongs to \(L\) and lies in the direct sum of the local orthogonal complements. This is a physical orthogonal decomposition. Induction on the remaining qubits completes existence.

Conversely, suppose \(\mathbb H(X)\) for an ordinary indecomposable \(X\) had a nontrivial PLC factorization. Neither factor could contain a local pure qubit, by additivity of the \(\ell_i\). The construction just proved would give at least two ordinary indecomposables from each nonzero physical factor. This contradicts \hyperlink{Lemma1}{Lemma~1}, since the ordinary diagram of \(\mathbb H(X)\) has exactly two indecomposable summands, \(X\) and \(X^\vee\).

For uniqueness, let \(m_X\) be the multiplicity of an ordinary indecomposable \(X\) in \(M\). If \(X\not\simeq X^\vee\), then \(m_X=m_{X^\vee}\), and this common number is the physical multiplicity. If \(X\simeq X^\vee\), the physical multiplicity is \(m_X/2\). These values are forced by Lemma 1. Conversely, \(\mathbb H(X)\) and \(\mathbb H(X^\vee)\) are related by Hadamard operations on all qubits.

Finally, each removed local pure qubit can be represented by \(|0\rangle\), the state of the zero code in a one-bit space. Code direct sums give grouped state products. Since the local pure-qubit counts are additive and invariant, restoring them preserves uniqueness and gives the claimed phase-free representative.

\subsection{The complete list}

For a physical factor \(\mathbb H(X)\), the number of qubits at party \(i\) is \(w_i\), and the total is \(N=s\). Apart from one pure qubit at a specified party, the list is as follows.

\par\noindent\(\bullet\)\enspace \textbf{Defect one.} For each odd \(N\ge3\), there are four labeled factors. At \(N=4k+1\), \(k\ge1\), one party has \(k+1\) qubits and the others have \(k\). At \(N=4k+3\), \(k\ge0\), one has \(k\) and the others have \(k+1\). The exceptional party specifies the type.\par
\par\noindent\(\bullet\)\enspace \textbf{Defect two.} For each \(N=4k\), \(k\ge1\), there is one type, with \(k\) qubits per party.\par
\par\noindent\(\bullet\)\enspace \textbf{Homogeneous chains.} For a chain of length \(m\), the total is \(N=2m\). If \(m=2k\), each party has \(k\) qubits and there are three types, one for each complementary support class. If \(m=2k+1\), two parties have \(k+1\) qubits and the others have \(k\). There are six types, specified by the larger pair.\par
\par\noindent\(\bullet\)\enspace \textbf{Irreducible powers.} Each monic irreducible \(h\) of degree at least two and each \(a\ge1\) give one type, with \(k=a\deg h\) qubits per party.\par

For defect one and two the ordinary representatives are the positive reverse-reflection iterates described above. The negative-defect representatives give the same physical types by duality. For chains the count uses the reversal of the grade sequence under duality. Irreducible-power diagrams are self-dual. There is no further quotient by permutations of labels.

\subsection{Recovering multiplicities}

Given independent stabilizer generators, first compute and remove the spaces \(L\cap S_i\). If nothing remains, the nonlocal multiset is empty. Otherwise compute

\[\fitmath{\operatorname{End}(M)=
\{a\in\operatorname{End}_K(L):
a(\ker f_i)\subseteq\ker f_i\text{ for all }i\}.}\]

Search for an idempotent \(a\ne0,I\). If one exists, split into its kernel and image and recurse. Exhaustive search over the finite field suffices. Once there are no more such idempotents, recognize the ordinary factors by defect, stopping position, complementary coordinates, chain length and grade, or elementary divisor. The multiplicity rule in \hyperlink{Theorem1}{Theorem~1} completes recovery.

Let \(\mathcal T\) denote the nonlocal physical types and \(\mathbf w(X)\) the labeled qubit distribution of type \(X\). The formal generating function for all PLC classes is

\[\fitmath{\prod_{i=1}^4\frac1{1-z_i}
\prod_{X\in\mathcal T}
\frac1{1-\prod_i z_i^{w_i(X)}}.}\]

Only finitely many factors contribute to any fixed multidegree. Setting the variables of absent parties to zero specializes the classification to fewer parties.

For three parties, the list reduces to the pure local qubits, Bell pairs, and GHZ states of~\cite{bfg}. After removing pure local qubits, the GHZ multiplicity \(g\) and Bell multiplicities \(b_{ij}\) satisfy

\[\fitmath{g=N-\dim(L_{12}+L_{13}+L_{23}),\qquad
b_{ij}=\frac{\dim L_{ij}-g}{2}.}\]

A Bell factor contributes two dimensions to its own \(L_{ij}\). A GHZ factor contributes a line to each of the three pair-supported spaces, with the three two-body \(Z\) stabilizers together spanning two dimensions. Additivity gives the formulas.

\section{Recovering ordinary multiplicities under local unitaries}

The classification above uses binary labels. An arbitrary local unitary need not respect them. We now construct tests from operator spaces associated with the density matrix.

\subsection{Pauli algebras, projections, and contractions}

For \(U\le S_i\), let

\[\fitmath{\mathcal P_i(U)=
\operatorname{span}_{\mathbb C}\{P_u:u\in U\}.}\]

This is a unital star algebra of complex dimension \(2^{\dim U}\). Orthogonality of the Pauli basis, its multiplication law, and the commutator signs imply

\[\fitmath{\begin{aligned}
\mathcal P_i(U)\cap\mathcal P_i(V)
&=\mathcal P_i(U\cap V),\\
\operatorname{span}\mathcal P_i(U)\mathcal P_i(V)
&=\mathcal P_i(U+V),\\
\mathcal P_i(U)'&=\mathcal P_i(U^{\perp_{\omega_i}}).
\end{aligned}}\tag{10}\label{eq:10}\]

For the last identity, conjugation by a Pauli is diagonal in the Pauli basis, with the commutator signs as eigenvalues.

Use the unnormalized Hilbert–Schmidt inner product. Project the density matrix orthogonally onto \(\bigotimes_i\mathcal P_i(U_i)\). By \eqref{eq:1}, the resulting tensor is

\[\fitmath{\begin{aligned}
R&=2^{-N}\sum_{a\in Z}S_a,\\
Z&=\{a\in L:f_i(a)\in U_i\text{ for all }i\},\\
\|R\|_{\mathrm{HS}}^2&=2^{\dim Z-N}.
\end{aligned}}\tag{11}\label{eq:11}\]

The space of contractions of \(R\) against arbitrary linear functionals at all positions other than \(i\) is exactly \(\mathcal P_i(f_iZ)\). One inclusion follows from the expansion. For the reverse inclusion, deleting party \(i\) still distinguishes all labels \(a\in L\) by \eqref{eq:2}, so dual-basis functionals on the remaining positions can isolate every summand.

Starting with the scalar and full matrix algebras, intersections, products, commutants, Hilbert–Schmidt projections, and contraction spaces all transform naturally under local unitary conjugation. This does not require an arbitrary prescribed Pauli subspace to remain a Pauli subspace after conjugation.

We will also need the following product property.

\result{Lemma}{6}{}Suppose a stabilizer state satisfying \eqref{eq:2} becomes \(\alpha\otimes\beta\) after party-local unitaries, where \(\alpha,\beta\) are arbitrary pure states. Every operator space and projected tensor constructed by the operations above splits as a tensor product across the corresponding collections of registers.

\par\smallskip\noindent\emph{Proof.}\enspace The scalar and full matrix algebras split. For finite-dimensional vector subspaces,

\[\fitmath{(A\otimes B)\cap(C\otimes D)
=(A\cap C)\otimes(B\cap D).}\]

This follows by choosing bases adapted to the two intersections separately. Linear spans of matrix products also split.

The orthogonal projection onto a tensor-product subspace is the product of the orthogonal projections. Contraction spaces split because product functionals span all linear functionals.

If a nonzero product space \(A\otimes B\) is a unital star algebra, then \(A,B\) contain their respective identities. Applying multiplication and adjoints to elements with identity in the opposite factor shows that each is itself a unital star algebra. Consequently

\[\fitmath{(A\otimes B)'=A'\otimes B':}\]

one first imposes commutation with \(A\otimes I\), and then with \(I\otimes B\).

These observations prove the assertion inductively. In addition, the two factors of any nonzero product subspace are uniquely recovered by taking the spans of contractions against the other factor. Equality or inclusion of two nonzero product subspaces therefore implies the corresponding equality or inclusion of their factor spaces.

\subsection{Tree-shaped morphism tests}

Let \(X\) be an ordinary test diagram with surjective arms. Choose a center basis \(e_1,\ldots,e_m\) and a basis of each \(\ker f_i^X\).

Make a bipartite incidence graph with one variable vertex per center basis vector and one constraint vertex per chosen kernel basis vector. Label a constraint by its endpoint \(i\), and join it to the variables having nonzero coefficient in that kernel vector. Call the choices a tree basis if this graph is a tree.

\result{Lemma}{7}{}If \(X\) has a tree basis, the following data are recoverable by PLU-natural operations on the state with diagram \(M\):

\par\noindent 1. The integer \(h_X(M)=\dim_K\operatorname{Hom}(X,M)\).
\par\noindent 2. For every center basis vector \(e_j\) and party \(i\), the operator space

\[\fitmath{\mathcal P_i\bigl(
\{f_i g(e_j):g\in\operatorname{Hom}(X,M)\}
\bigr).}\]

\par\smallskip\noindent\emph{Proof.}\enspace A morphism is determined by its center values \(y_j=g(e_j)\in L\). A constraint vertex \(t\) labeled \(i\), with neighbor set \(J_t\), imposes

\[\fitmath{\sum_{j\in J_t}f_i(y_j)=0.}\tag{12}\label{eq:12}\]

Together these equations are exactly the kernel-preservation criterion for inducing the endpoint maps.

Root the tree at a variable vertex and proceed upward.

At a variable, intersect the restrictions coming from its child constraints separately for each party. An unrestricted party uses the full matrix algebra. Formula \eqref{eq:11} recovers the dimension of the permitted center space \(Z\) as \(N+\log_2\|R\|_{\mathrm{HS}}^2\), and contractions recover the algebras of the local images of \(Z\). Every permitted value has the same number of extensions down the subtree, since a nonempty fiber of a linear map is a coset of its kernel.

At a constraint labeled \(i\), let \(Z_j\) be the permitted center spaces of its child variables. The permitted label of the parent variable is in

\[\fitmath{U=\sum_j f_iZ_j.}\]

For each permitted parent label, the base-two logarithm of the number of choices of child values is

\[\fitmath{\sum_j\dim Z_j-\dim U.}\]

The algebra \(\mathcal P_i(U)\) is the linear span of products of the incoming algebras by \eqref{eq:10}, so \(\dim U=\log_2\dim_{\mathbb C}\mathcal P_i(U)\). Add the logarithms of the extension counts in the child subtrees. When there are no child variables, the permitted parent label is zero and its algebra is scalar.

Distinct branches of the tree have no common variables other than their connecting vertex. The extension counts therefore multiply without further consistency conditions. At the root, adding the dimension of its allowed center space gives the logarithm of the total number of morphisms, which is \(h_X(M)\). Choosing each variable in turn as root gives the second assertion.

This recursion does not directly apply to arbitrary cyclic systems of kernel constraints. The next step is to construct enough tree bases.

\subsection{Tree bases for positive defect and chains}

\result{Lemma}{8}{}Every full-support positive-defect ordinary indecomposable and every homogeneous chain has a tree basis.

\par\smallskip\noindent\emph{Proof.}\enspace We give separate constructions.

For defect one, let \(A_m\) denote the diagram of center dimension \(m\), with the exceptional endpoint to be specified. In coordinates \(x_1,\ldots,x_m\), let the four arms read, respectively,

\par\noindent\(\bullet\)\enspace \(x_j\) for odd \(j\);\par
\par\noindent\(\bullet\)\enspace \(x_j+x_{j+1}\) for odd \(j<m\);\par
\par\noindent\(\bullet\)\enspace \(x_j\) for even \(j\);\par
\par\noindent\(\bullet\)\enspace \(x_j+x_{j+1}\) for even \(j<m\).\par

The endpoint dimensions sum to \(2m-1\). For the first and third arms the kernel bases consist of individual coordinate vectors. For the second and fourth, use the corresponding adjacent sums and the individual vectors at unread coordinates. The two-term constraints form a path, and the remaining constraints are leaves.

To check indecomposability, the first and third arms force a center endomorphism \(A\) to preserve coordinate parity. The second and fourth together give the difference map

\[\fitmath{D(x)=(x_1+x_2,\ldots,x_{m-1}+x_m),}\]

and \(DA=BD\) for a parity-preserving \(B\). Write \(D=D_0+D_1\), where \(D_0\) reads the first \(m-1\) coordinates and \(D_1\) the last \(m-1\). Their parity behavior is different, so

\[\fitmath{D_0A=BD_0,\qquad D_1A=BD_1.}\]

The first \(m-1\) rows of \(A\) are \([B\ 0]\), and its last \(m-1\) rows are \([0\ B]\). On overlapping rows these identities force \(B\) to be constant along each diagonal parallel to the main diagonal. The zero boundary entries force every off-diagonal to vanish. Thus \(A,B\) are the same scalar. The case \(m=1\) follows directly.

In this order, the exceptional endpoint is the first when \(m\) is odd and the fourth when \(m\) is even. Assigning the arms to the required labels gives all defect-one diagrams, including the single-arm starting diagram \(A_1\).

For defect two, take \(A=A_k\) and \(B=A_{k+1}\) with the same exceptional party, choosing their arm orders accordingly. Replace each outward diagram by the inward inclusions \(j_i^X:K_i^X\to V_X\) of its arm kernels. This preserves morphism spaces.

Write \(m_X=\dim V_X\). For the inward orientation, the dimension of the space of maps minus the dimension of the arrow equations is

\[\fitmath{\chi(X,Y)=m_Xm_Y-
\sum_i\dim K_i^X\,(m_Y-\dim K_i^Y).}\]

This equals the corresponding value for the outward orientation, since \(w_i^X=m_X-\dim K_i^X\). Here \(w_i^B=k-w_i^A=\dim K_i^A\). Substituting the defect-one dimensions gives

\[\fitmath{\chi(A,B)=-1,\qquad \chi(B,A)=0.}\]

Since \(A\) stops first, \hyperlink{Lemma2}{Lemma~2} gives \(\operatorname{Hom}(A,B)=0\).

We also have \(\operatorname{Hom}(B,A)=0\). To see this, return to the outward orientation and apply simultaneous source reflections. For general dimensions \(x_v,y_v\) on an oriented graph, the expression

\[\fitmath{\chi(X,Y)=\sum_vx_vy_v-\sum_{v\to w}x_vy_w}\]

is invariant under a reversible simultaneous source reflection: substitute \(x_v'=\sum_{w\sim v}x_w-x_v\) and its analogue for \(y_v'\) at the reflected vertex, and reverse the incident arrows. When \(A\) stops at a source simple, maps from \(B\) to \(A\) have dimension equal to the dimension of \(B\) at that source. This is precisely \(\chi(B,A)\) at that instant, hence zero.

Now form an extension with inward arrow matrices

\[\fitmath{\begin{pmatrix}
j_i^B&\eta_i\\
0&j_i^A
\end{pmatrix},
\qquad \eta_i:K_i^A\to V_B.}\]

Changing split sections changes the off-diagonal blocks by the image of

\[\fitmath{(a,(b_i)_i)\longmapsto(j_i^B b_i-a j_i^A)_i,}\]

where \(a:V_A\to V_B\) and \(b_i:K_i^A\to K_i^B\). This map has kernel \(\operatorname{Hom}(A,B)=0\). Since \(\chi(A,B)=-1\), its image has codimension one. Some matrix unit in the previously chosen bases lies outside the image. Use that single matrix unit for \(\eta\).

The four inclusion maps remain injective. Their incidence graph acquires exactly one edge between the two existing trees, and hence is a tree.

Any endomorphism of the extension preserves \(B\), since \(\operatorname{Hom}(B,A)=0\). Its induced maps on \(B,A\) are scalars. If the scalars differed, the off-diagonal morphism equations would put \(\eta\) in the image of the section-change map, contrary to its choice. Subtracting the common scalar leaves a morphism factoring through \(A\to B\), which must vanish. The extension is therefore indecomposable. Its center dimension is \(2k+1\) and its defect is two. It is the required diagram.

Finally, in the coordinates \eqref{eq:6} of a homogeneous chain, the four kernels are the two grade spaces and their images under \(I+S\). They have bases consisting of individual vectors and adjacent sums. The adjacent sums form a path and all other constraints are leaves.

\subsection{Recovering the nonperfect part}

\result{Lemma}{9}{}For a stabilizer state satisfying \eqref{eq:2}, the multiplicities of all positive-defect, negative-defect, and homogeneous-chain ordinary summands are PLU invariants. If two such states are PLU equivalent, their remaining irreducible-power physical components are PLU equivalent as well.

\par\smallskip\noindent\emph{Proof.}\enspace It suffices to use full-support positive-defect diagrams and chains of center dimension at most \(N=\dim L\), since no ordinary summand can have larger center dimension.

First order the positive-defect indecomposables by stopping time, including the position within a reflection round. Equal stopping positions give isomorphic objects by reversing the reflections. Let \(\prec\) denote this order. By \hyperlink{Lemma2}{Lemma~2}, a test \(X\) has no morphisms to later positive-defect objects or to nonpositive-defect objects, and its own endomorphism space has dimension one. Therefore

\[\fitmath{m_X=h_X(M)-
\sum_{Y\prec X}m_Y\dim_K\operatorname{Hom}(X,Y).}\]

The right-hand side involves only previously recovered multiplicities and morphism dimensions computable by \eqref{eq:5}. Lemmas 7 and 8 make the required \(h_X(M)\) PLU invariant. Ordinary self-duality of \(M\) simultaneously gives the negative-defect multiplicities.

For the chain tests, subtract the contributions of the now known nonzero-defect summands. Different simple-factor classes in the proof of \hyperlink{Lemma3}{Lemma~3} have no morphisms between them. Fix one chain class and its prescribed common coordinate order.

Let \(h(l,c)\) be the resulting morphism dimension from the chain of length \(l\) and initial grade \(c\) to the remaining summands in that class, and put \(h(0,c)=0\). A chain morphism preserves grades and commutes with \(S\). Its generator may be sent to any target vector of grade \(c\) killed by \(S^l\).

It follows that

\[\fitmath{b(l,c)=h(l,c)-h(l-1,c)}\]

counts target chains of length at least \(l\) whose \(l\)-th vector from the end has grade \(c\). The multiplicity of exactly length \(l\) and initial grade \(c\) is

\[\fitmath{b(l,c)-b(l+1,1-c),}\]

with \(b(N+1,c)=0\). This recovers all three chain classes.

The integers just recovered do not identify the different irreducible polynomials. We isolate the remaining physical component at the operator level.

At party \(i\), generate a unital star algebra \(\mathcal A_i\) from the spaces in \hyperlink{Lemma7}{Lemma~7} obtained from every positive-defect and chain test above, with each of its variables used as root.

A positive-defect test cannot map into any nonpositive-defect summand. A chain cannot map into a negative-defect summand, since dualizing would give a positive-to-zero-defect morphism. Nor can it map into the irreducible-power class. On the other hand, every positive-defect summand and every chain occurs as the image of its own inclusion, and the root images span all its endpoint labels.

In the physical decomposition of \hyperlink{Theorem1}{Theorem~1}, the result is therefore

\[\fitmath{\mathcal A_i=
\mathcal D_i^+\otimes
\operatorname{End}(\mathcal H_i^{\mathrm{ch}})
\otimes I_{\mathrm{perf}}.}\tag{13}\label{eq:13}\]

Here \(\mathcal D_i^+\) is a maximal commuting algebra on the physical nonzero-defect component. Indeed, the positive-defect half of each such block is Lagrangian in its endpoint, so its commuting Pauli algebra has complex dimension equal to the local Hilbert-space dimension and is a full diagonal algebra in suitable coordinates. The chain summands and their duals provide the entire matrix algebra on the chain component. The irreducible-power component contributes only scalars.

Choose at each party a minimal central projection of \(\mathcal A_i\) such that the joint projection of the state is nonzero. Such a choice exists because the minimal central projections sum to the identity. PLU equivalence carries the chosen projections and the normalized projected states to their counterparts.

The projections restrict the nonzero-defect component to a one-dimensional space at each party. On the compressed local spaces, the algebra in \eqref{eq:13} becomes

\[\fitmath{\operatorname{End}(\mathcal H_i^{\mathrm{ch}})
\otimes I_{\mathrm{perf}}.}\]

A unitary conjugating one such algebra to another, with matching factor dimensions, splits into unitaries on the two factors. Indeed, the images of the matrix units give a star isomorphism of full matrix algebras, implemented by a unitary on the first factor. After removing that unitary, the remaining unitary belongs to the commutant \(I\otimes\operatorname{End}(\mathcal H_i^{\mathrm{perf}})\).

The joint projection has only selected a nonzero product coordinate in the nonzero-defect component. The chain and irreducible-power components remain in their original product. Applying the unitary splitting and tracing out the chain component gives PLU equivalence of the irreducible-power components.

\subsection{Rigidity of perfect stabilizer states}

For a four-party pure state of local dimension \(d=2^m\), perfection means that every two-party reduction is \(I/d^2\).

For a perfect stabilizer state, \eqref{eq:1} excludes every nonidentity stabilizer supported on at most two parties. The projection of its label space onto any two parties is injective, since its kernel is supported on the complementary two parties. Both spaces have dimension \(4m\), so the projection is an isomorphism. Conversely, these six isomorphisms imply perfection by \eqref{eq:1}.

The stabilizers supported on any chosen triple form the kernel of the projection onto the omitted party. By \eqref{eq:2}, this kernel has dimension \(4m-2m=2m\), and hence \(d^2\) elements. Projection onto any one of the three parties is injective and thus bijective. In particular,

\[\fitmath{\rho_{123}=d^{-3}\sum_a
\epsilon_a P_a\otimes
P_{\sigma(a)}\otimes P_{\pi(a)},}\tag{14}\label{eq:14}\]

where \(\epsilon_a\in\{1,-1\}\) and \(\sigma,\pi\) are linear bijections of label spaces.

Contracting the third operator position gives

\[\fitmath{R_{12}=
\operatorname{span}_{\mathbb C}
\{P_a\otimes P_{\sigma(a)}:a\in S_1\}.}\tag{15}\label{eq:15}\]

This is the diagonal span of two bases. Its nonzero product vectors lie on exactly the \(d^2\) displayed rays: in these bases, an element is represented by a diagonal matrix, and it has rank one exactly when one diagonal entry is nonzero.

\result{Theorem}{2}{}For two pure qubit stabilizer states on at most four parties with corresponding local dimensions equal,

\[\fitmath{\psi\simeq_{\mathrm{PLU}}\phi
\quad\Longleftrightarrow\quad
\psi\simeq_{\mathrm{PLC}}\phi.}\]

For perfect four-party stabilizer states, every witnessing product of local unitaries consists of local Clifford unitaries.

\par\smallskip\noindent\emph{Proof.}\enspace In the perfect case, PLU conjugation preserves the product rays of \eqref{eq:15}. Using triples covering every party shows that each local unitary sends all Pauli basis rays to Pauli basis rays. Hermiticity restricts the phases to signs, so each unitary normalizes the Pauli group and is Clifford.

In general, first remove local pure qubits. Their multiplicities are determined by the one-party ranks in \eqref{eq:1}, and a witnessing PLU restricts to a unitary on the corresponding supports.

\hyperlink{Lemma9}{Lemma~9} recovers all ordinary multiplicities except those of irreducible powers and gives PLU equivalence of the remaining physical components. The equal-pair-projection property of \eqref{eq:7} and its dual is preserved under direct sums. Thus a nonempty remaining component is perfect. The preceding argument makes its PLU equivalence a PLC equivalence; an empty component needs no comparison.

\hyperlink{Theorem1}{Theorem~1} now gives PLC equivalence of the full states after restoring the local pure qubits. The reverse implication follows from the definition of PLC.

For nonperfect states the theorem asserts existence of a Clifford transformation, not that every witnessing unitary is Clifford. A Bell state, for example, has symmetries \(U\otimes\overline U\) for arbitrary unitaries \(U\).

\section{Indecomposability against arbitrary pure factors}

\hyperlink{Theorem2}{Theorem~2} compares stabilizer states. We next exclude decompositions whose proposed factors have no assumed stabilizer structure.

Suppose a nonlocal factor from \hyperlink{Theorem1}{Theorem~1} becomes \(\alpha\otimes\beta\) after local unitaries, with

\[\fitmath{\mathcal H_i\simeq
\mathcal H_i^\alpha\otimes\mathcal H_i^\beta.}\]

All local factor dimensions are powers of two since their products are powers of two. The original one-party marginals are maximally mixed. Taking the partial traces of their product decompositions shows that both unknown factors also have maximally mixed one-party marginals.

\subsection{Splitting a diagonal contraction space}

\result{Lemma}{10}{}Let

\[\fitmath{R=\operatorname{span}\{A_u\otimes B_u:u\in U\},}\]

where each of the two finite families is linearly independent. Suppose that after splitting each of the two positions into \(\alpha,\beta\) registers and regrouping, \(R=R_\alpha\otimes R_\beta\).

Then every \(A_u,B_u\) is a simple tensor across its two registers. The product rays of \(R\) are exactly the Cartesian products of the product rays of the two factor spaces.

Suppose further that \(U\) is a binary linear space and that \(A_u,B_u\) are fixed unitary conjugates of Pauli representatives with injective linear label maps from \(U\), with \(u=0\) giving the identities. Then

\[\fitmath{U=U_\alpha\oplus U_\beta,}\]

where \(U_\alpha\) consists of labels acting only on \(\alpha\) at both positions, and likewise for \(U_\beta\). Membership can be tested at either position alone.

\par\smallskip\noindent\emph{Proof.}\enspace The diagonal rank-one criterion used for \eqref{eq:15} shows that \(R\) has only the displayed finite set of product rays across its two positions.

For \(A_u\otimes B_u\in R\), write \(A^\alpha,A^\beta\) for the two Schmidt support spaces of \(A_u\) as a tensor of operator spaces on its registers, and likewise \(B^\alpha,B^\beta\) for \(B_u\). Contracting against the other pair of registers gives

\[\fitmath{A^\alpha\otimes B^\alpha\subseteq R_\alpha,\qquad
A^\beta\otimes B^\beta\subseteq R_\beta.}\]

If any support space had dimension greater than one, fixing nonzero vectors in the other support spaces and varying a ray in that space would produce infinitely many product rays in \(R\). Thus every \(A_u,B_u\) splits.

Any pair of product rays of \(R_\alpha,R_\beta\) now gives a product ray of \(R\). Conversely every product ray of \(R\) splits in this way by the first assertion. Uniqueness of simple-tensor factorization up to scalars gives the Cartesian-product assertion.

In the Pauli setting, pair the \(\alpha\) part of a ray with the \(\beta\) part of the identity ray, and conversely. The resulting two rays have labels summing to the original label, since projective Pauli multiplication is binary label addition and the label maps are injective.

If a ray acts only on \(\alpha\) at the first position, pair its \(\beta\) part with the identity's \(\alpha\) part. The resulting ray is the identity at the first position, so its label must be zero. It is therefore also the identity at the second position. This proves that one-position testing suffices. The same reasoning works in the other direction.

The two one-sided label sets are closed under addition, have zero intersection, and the pairing construction decomposes every label into their sum.

\subsection{Perfect factors}

Apply \hyperlink{Lemma10}{Lemma~10} to \eqref{eq:15}. The three-party reduction splits across the unknown factors, as does its contraction space. Every party can be one of the two positions in this construction. Thus

\[\fitmath{S_i=S_i^\alpha\oplus S_i^\beta}\]

at every party. Labels from the two subspaces act on different registers after conjugation and therefore commute. The subspaces are symplectically orthogonal, and the nondegeneracy of the total form makes both restrictions nondegenerate.

The Pauli span associated with \(S_i^\alpha\) is contained, after conjugation, in \(\operatorname{End}(\mathcal H_i^\alpha)\otimes I\), and likewise for \(\beta\). The products of the two dimensions on either side equal the dimension of the full local matrix algebra. Both inclusions are therefore equalities.

Adapted symplectic bases and Clifford lifting take the two label subspaces to standard separate Pauli registers. After removing these Clifford transformations, the original local unitaries preserve the two full matrix factor algebras. The matrix-unit argument used in \hyperlink{Lemma9}{Lemma~9} makes them products of unitaries on the two registers.

Consequently a PLU factorization of a perfect stabilizer state into arbitrary pure states implies a PLC factorization. The pure factors of the latter are stabilizer states by \eqref{eq:1}. This excludes any nontrivial PLU factorization of an indecomposable irreducible-power factor.

\subsection{Positive-defect factors}

Let the physical factor be \(\mathbb H(X)\), with \(X\) a positive-defect ordinary indecomposable. Use \(X\) itself as a tree test. \hyperlink{Lemma2}{Lemma~2} gives

\[\fitmath{\operatorname{Hom}(X,X\oplus X^\vee)=Kg,}\]

where \(g\) is the ordinary inclusion into the first summand.

Root the tree at any center basis vector \(e_j\). Its permitted center values are exactly \(0,g(e_j)\). The root projection from \eqref{eq:11} is

\[\fitmath{2^{-N}(I+S_{g(e_j)}).}\]

By \hyperlink{Lemma6}{Lemma~6} this tensor splits across \(\alpha,\beta\). At every party its contraction space has dimension one or two. If the dimension is two, the split unital algebra must have a two-dimensional factor and a one-dimensional scalar factor. The corresponding nonidentity Pauli thus acts only on one collection of registers.

If different nonidentity positions of the same root label acted on different collections, the regrouped root tensor would be proportional to

\[\fitmath{I\otimes I+A\otimes B}\]

with \(A,B\) both nonscalar. This has tensor rank two across the proposed factors, contradicting the product property. Every root label is therefore assigned entirely to \(\alpha\) or entirely to \(\beta\).

Set all \(\beta\)-assigned root values to zero and retain the \(\alpha\)-assigned values. These modified values still satisfy \eqref{eq:12}. In fact, each original constraint says that a product of local Paulis is scalar. After conjugation this product acts separately on the two factors, and a product of two invertible operators on different factors can be scalar only when both operators are scalar.

The modified assignment is another morphism from \(X\) to \(\mathbb H(X)\). There are just the two morphisms \(0,g\), so all root labels must be assigned to the same factor.

At every party these labels generate the maximal commuting algebra of the positive-defect half in \eqref{eq:13}. A nontrivial register of the other factor would contribute a full noncommutative matrix algebra to its commutant, which is impossible for a maximal commuting algebra. Thus the other factor is everywhere one-dimensional.

\subsection{Homogeneous-chain factors}

It remains to rule out an arbitrary factorization of a chain block. Let \(X\) be a chain of length \(m\). The diagram \(M=X\oplus X^\vee\) consists of two length-\(m\) chains with reversed grade sequences.

Use the coordinates \eqref{eq:6} on the entire center \(L\), with \(E,F,S\) the direct sums of the operators of the two chains. The shift of the dual chain is the transpose of the original shift. Let \(V_c\) be the grade-\(c\) subspace of \(E\). In the chosen coordinate order, \(V_1,V_0\) are identified with the local label spaces of the first and second parties, respectively. Set

\[\fitmath{B_{j,c}=V_c\cap\ker S^j,\qquad 0\le j\le m.}\]

The sum \(D\) of the first two local symplectic forms in these joint coordinates is nondegenerate and equals the sum for the other two parties. Both \(E,F\) are self-adjoint for \(D\), and so is \(S\), being a polynomial in \(E+F\).

Since both chains have length \(m\),

\[\fitmath{\operatorname{im}S^j=\ker S^{m-j}.}\]

The two grades are orthogonal, and \(\ker S^j=B_{j,0}\oplus B_{j,1}\). Self-adjointness and nondegeneracy give

\[\fitmath{B_{j,c}^{\perp_{V_c}}
=V_c\cap\operatorname{im}S^j
=B_{m-j,c}.}\tag{16}\label{eq:16}\]

We next realize the layers \(B_{j,c}\) by operator-space operations and transfer strict inclusions along the chains.

By \eqref{eq:6}, the grade-\(c\) subspace of \(F\) is \((I+S)V_c\). When \(c=0\), restrict the third party's labels to zero in \eqref{eq:11}; when \(c=1\), restrict the fourth party's labels to zero. This uses the scalar algebra at the specified position and full algebras at unrestricted positions.

Regarding the position corresponding to \(V_c\) as input and the one corresponding to \(V_{1-c}\) as output, the allowed label pairs are exactly

\[\fitmath{(u,Su),\qquad u\in V_c.}\]

Further restricting the input to \(\mathcal P(U)\) gives output contraction space \(\mathcal P(SU)\). Restricting the output instead to \(\mathcal P(W)\) gives input contraction space \(\mathcal P(S^{-1}W\cap V_c)\).

By \hyperlink{Lemma6}{Lemma~6} these operations act separately on the two unknown factors. Starting with \(B_{0,c}=0\) and taking successive inverse images gives

\[\fitmath{\mathcal P(B_{j,c})
=\mathcal A_{j,c}^\alpha\otimes\mathcal A_{j,c}^\beta.}\tag{17}\label{eq:17}\]

Here the given local unitary conjugations are implicit.

For \(1\le j\le m\),

\[\fitmath{\begin{aligned}
SB_{j,c}&=B_{j-1,1-c},\\
S^{-1}B_{j-1,1-c}\cap V_c&=B_{j,c}.
\end{aligned}}\tag{18}\label{eq:18}\]

For the first equality, \(B_{j-1,1-c}\) lies in \(\ker S^{m-1}=\operatorname{im}S\). Every vector in it has a preimage of grade \(c\), necessarily killed by \(S^j\). The second equality is the definition of the kernel filtration.

For \(u=\alpha,\beta\), denote the separate input-to-output and output-to-input operations by \(\Phi_c^u,\Psi_c^u\). The splitting property, \eqref{eq:18}, and uniqueness of the factors of nonzero product subspaces give

\[\fitmath{\begin{aligned}
\Phi_c^u(\mathcal A_{j,c}^u)
&=\mathcal A_{j-1,1-c}^u,\\
\Psi_c^u(\mathcal A_{j-1,1-c}^u)
&=\mathcal A_{j,c}^u.
\end{aligned}}\]

Applying these identities at consecutive indices shows that for \(j\ge2\),

\[\fitmath{\begin{aligned}
\mathcal A_{j,c}^u=\mathcal A_{j-1,c}^u
\quad\Longleftrightarrow\quad
\mathcal A_{j-1,1-c}^u=\mathcal A_{j-2,1-c}^u.
\end{aligned}}\tag{19}\label{eq:19}\]

We have neither assigned binary labels to the unknown factors nor assumed these operations are inverse on arbitrary subspaces.

Define the dimension increments

\[\fitmath{\delta_{j,c}^u=
\log_2\dim_{\mathbb C}\mathcal A_{j,c}^u-
\log_2\dim_{\mathbb C}\mathcal A_{j-1,c}^u.}\]

They are nonnegative by inclusion of the layer algebras and the factorwise inclusion property of Lemma 6. Each factor dimension is a power of two because the product of the two positive integer dimensions in \eqref{eq:17} is a power of two. Thus all increments are integers.

At layer zero both algebras are scalar. At layer \(m\) they are the entire matrix algebras of the corresponding registers, whose logarithmic dimensions are even integers.

Equation \eqref{eq:19} shows that whether a particular factor grows is unchanged when increasing \(j\) by one and flipping the grade. Moreover, \eqref{eq:10}, \eqref{eq:16}, and \eqref{eq:17} imply

\[\fitmath{(\mathcal A_{j,c}^u)'=\mathcal A_{m-j,c}^u.}\]

Hence growth at step \(j\) in a fixed grade is equivalent to growth at step \(m+1-j\) in that grade.

Suppose first that \(m\) is even. The two chains have different terminal grades. At each \((j,c)\), the total increment \(\delta_{j,c}^\alpha+\delta_{j,c}^\beta\) is one. Exactly one factor grows there. Equation \eqref{eq:19} propagates this choice along each alternating sequence of grades. The first and last steps in the same grade are assigned to the same factor by \eqref{eq:16}. Since \(m-1\) is odd, this connects the two alternating sequences. All growth belongs to one factor.

Suppose instead that \(m\) is odd. The two chains have the same terminal grade. One alternating sequence has total increment two at every step, and the other has total increment zero. If both factors grow anywhere on the active sequence, \eqref{eq:19} forces both to grow everywhere on it, each by one. The final logarithmic dimensions for either factor at the first two parties would then be

\[\fitmath{(m+1)/2,\qquad(m-1)/2}\]

in some order. Exactly one of these is odd, contradicting the full matrix algebras at the last layer.

In either case the same factor is one-dimensional at both of the first two parties. Both complementary two-party reductions of the original state have full rank, because the corresponding label projections are isomorphisms. The reductions of the unknown factor on both sides must therefore also have full rank. Their Schmidt ranks agree since that factor is pure. Having rank one on the first side forces its remaining two local dimensions to be one as well.

\result{Theorem}{3}{}Every PLC indecomposable in \hyperlink{Theorem1}{Theorem~1} remains indecomposable under PLU into arbitrary pure-state factors.

\par\smallskip\noindent\emph{Proof.}\enspace The three nonlocal families have been treated above. A single local pure qubit is indecomposable because its only nontrivial local dimension is prime.

This conclusion does not assert that every arbitrary pure-state factorization of every decomposable stabilizer state has stabilizer factors.

\section{Five parties: nonunique factorization and cancellation}
We give the five-cycle instance of the odd-cycle construction in~\cite{diao}. Combined with \hyperlink{Theorem1}{Theorem~1}, it proves that five is the first number of parties at which uniqueness fails.

Let \(n\ge5\) be odd, \(m\ge1\), \(V=K^m\), \(q=2^m\), and let \(B\) be an invertible symmetric binary \(m\times m\) matrix. Indices are taken modulo \(n\). Define

\[\fitmath{|\Gamma_B\rangle=
q^{-n/2}\sum_{x\in V^n}
(-1)^{\sum_i x_i^{\mathsf T}Bx_{i+1}}
|x_1,\ldots,x_n\rangle.}\]

This is a stabilizer state, prepared using controlled-\(Z\) gates between adjacent parties.

Orthogonal sums of matrices give grouped tensor products of these states. If \(B'=M^{\mathsf T}BM\) for an invertible binary \(M\), the local relabeling \(x_i\mapsto M^{-1}x_i\) takes \(\Gamma_B\) to \(\Gamma_{B'}\).

For \(n=5\), put

\[\fitmath{P=\Gamma_{[1]},\qquad
H_5=\Gamma_J,\qquad
J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.}\]

\result{Theorem}{4}{}The states \(P,H_5\) are indecomposable under PLU into arbitrary pure states, and

\[\fitmath{P^{\otimes3}\simeq_{\mathrm{PLC}}P\otimes H_5.}\tag{20}\label{eq:20}\]

Five is the smallest number of parties for which PLC indecomposable factorization is nonunique. Both PLC and PLU cancellation fail at five parties.

\par\smallskip\noindent\emph{Proof.}\enspace The binary congruence

\[\fitmath{M=
\begin{pmatrix}
1&1&0\\
1&1&1\\
1&0&1
\end{pmatrix},
\qquad
M^{\mathsf T}I_3M=[1]\oplus J}\]

gives \eqref{eq:20}.

We first verify the PLC obstruction directly. In column coordinates for the dual labels, the stabilizer label space of \(\Gamma_B\) is

\[\fitmath{L_B=\{(x_i,z_i)_i:z_i=B(x_{i-1}+x_{i+1})\}.}\tag{21}\label{eq:21}\]

A nontrivial PLC factorization would give a nonzero, nonidentity, locally acting idempotent preserving \(L_B\) and self-adjoint for the local symplectic forms. Indeed, the two pure factors would be stabilizer states by \eqref{eq:1}, and the projection onto the first factor's Pauli coordinates could be pulled back through the Clifford transformation.

Write the local matrices of such an endomorphism as

\[\fitmath{\begin{pmatrix}A_i&C_i\\D_i&F_i\end{pmatrix}.}\]

Substitute into \eqref{eq:21} and compare the coefficients of \(x_{i-2}\) and \(x_{i+2}\). These positions are distinct from each other and the other three positions because \(n\ge5\). We obtain

\[\fitmath{BC_{i-1}B=BC_{i+1}B=0,}\]

so all \(C_i=0\). Comparing the remaining coefficients gives

\[\fitmath{D_i=0,\qquad F_iB=BA_{i-1}=BA_{i+1}.}\]

Step size two connects the odd cycle, so all \(A_i\) equal a single matrix \(A\) and \(F_i=BAB^{-1}\). Idempotence gives \(A^2=A\), and symplectic self-adjointness gives \(F_i=A^{\mathsf T}\). Consequently

\[\fitmath{A^2=A,\qquad A^{\mathsf T}B=BA.}\]

This would give a nontrivial nondegenerate orthogonal decomposition

\[\fitmath{V=\operatorname{im}A\perp_B\ker A.}\]

The one-dimensional form \([1]\) has no such decomposition. The form \(J\) is alternating, so its restriction to every line is degenerate. It also has none.

To exclude arbitrary PLU factorizations, observe from \eqref{eq:21} that the stabilizers on three consecutive parties \(i-1,i,i+1\) are exactly

\[\fitmath{Z_{Bu}\otimes X_u\otimes Z_{Bu},
\qquad u\in V.}\]

The outside \(X\) labels vanish, and the two outside \(Z\) equations at \(i-2,i+2\) force the endpoint \(X\) labels to vanish. The remaining stabilizers come from conjugating an \(X_u\) at the middle party by the graph preparation circuit. There are no internal edges at that party, so their signs are positive. The corresponding three-party reduction is

\[\fitmath{q^{-3}\sum_{u\in V}
Z_{Bu}\otimes X_u\otimes Z_{Bu}.}\tag{22}\label{eq:22}\]

Suppose a PLU transformation produces an arbitrary pure product \(\alpha\otimes\beta\). Contracting either endpoint of \eqref{eq:22} allows us to apply \hyperlink{Lemma10}{Lemma~10} to the other endpoint and the center.

Let \(U_{i,\alpha}\) be the subspace of \(X\) labels at party \(i\) acting only on \(\alpha\) after this transformation, and \(Z_{i,\alpha}\) the corresponding subspace of \(Z\) labels. \hyperlink{Lemma10}{Lemma~10} gives

\[\fitmath{\begin{aligned}
V&=U_{i,\alpha}\oplus U_{i,\beta},\\
BU_{i,\alpha}&=Z_{i-1,\alpha}=Z_{i+1,\alpha},
\end{aligned}}\]

and the same relations for \(\beta\). By step-two connectivity and invertibility of \(B\), all \(U_{i,\alpha}\) are one common subspace \(U\), and all \(U_{i,\beta}\) are one common subspace \(W\).

We have \(V=U\oplus W\). The operators \(X_u\) and \(Z_{Bw}\) act on different registers after conjugation, so they commute. Hence

\[\fitmath{u^{\mathsf T}Bw=0\qquad(u\in U,\ w\in W).}\]

Thus \(V=U\perp_B W\). If one subspace is zero, all local \(X,Z\) operators act on the other factor. Their products span the entire matrix algebra, so the first factor must be one-dimensional everywhere.

Any nontrivial pure-state PLU factorization would therefore give a nontrivial nondegenerate orthogonal decomposition of \(B\). This is impossible for both \([1]\) and \(J\).

Equation \eqref{eq:20} now gives indecomposable factorizations with three and two factors. The minimal party count follows from Theorem 1. Finally,

\[\fitmath{P^{\otimes2}\not\simeq_{\mathrm{PLU}}H_5,\qquad
P^{\otimes2}\otimes P
\simeq_{\mathrm{PLC}}H_5\otimes P.}\]

The first relation holds because \(P^{\otimes2}\) is decomposable and \(H_5\) is not. This proves failure of both cancellation laws.

The argument does not claim minimality in total qubit count.

The five-cycle also shows that the phase-free code normal form cannot extend to all five-party states. In the ordinary five-arm diagram of \(P\), the coefficient comparison in \eqref{eq:21}, without imposing self-adjointness or idempotence, allows only scalar endomorphisms when \(m=1\). The ordinary diagram is indecomposable. The state has no local pure qubits, whereas every nonzero full-support phase-free code state has an ordinary label diagram \(X\oplus X^\vee\) with both summands nonzero. PLC preserves ordinary diagram isomorphism, so \(P\) is not PLC equivalent to a phase-free binary code state.

\section{Perfect factors and ordinary Euclidean spectra}

\subsection{Classification and counting}

\result{Theorem}{5}{}The indecomposable four-party perfect stabilizer states are exactly the irreducible-power factors. For each integer \(k\ge1\), their number of labeled PLC classes at local dimension \(2^k\) is

\[\fitmath{J_k=\sum_{\substack{r\mid k\\r\ge2}}I_r,
\qquad
I_r=\frac1r\sum_{e\mid r}\mu(e)2^{r/e}.}\tag{23}\label{eq:23}\]

In particular, \(J_k=(1+o(1))2^k/k\).

\par\smallskip\noindent\emph{Proof.}\enspace By the perfect-state criterion preceding \hyperlink{Theorem2}{Theorem~2}, every pair projection of the label diagram must be an isomorphism. On an ordinary direct sum, this condition requires each summand's corresponding pair projection to be an isomorphism.

An ordinary diagram with all six pair projections isomorphic has center dimension equal to the sum of the dimensions of every endpoint pair. It therefore has defect zero. The last vector of a homogeneous chain is supported on only two endpoints, excluding chains. Conversely, every irreducible-power diagram \eqref{eq:7} and its dual have all six pair projections isomorphic. \hyperlink{Theorem1}{Theorem~1} now identifies precisely the stated physical factors.

For an explicit representative, let \(h\in K[z]\) be monic irreducible of degree at least two. For \(a\ge1\) set

\[\fitmath{\mathcal R=K[z]/(h(z)^a),\qquad
\lambda=z\bmod h^a,\qquad k=a\deg h.}\]

Identify the additive group of \(\mathcal R\) with \(K^k\). The state is

\[\fitmath{|A_{h,a}\rangle=
2^{-k}\sum_{x,y\in\mathcal R}
|x,y,x+y,x+\lambda y\rangle.}\tag{24}\label{eq:24}\]

Both \(\lambda\) and \(1+\lambda\) are units because \(h\ne z,z+1\). Every pair of displayed coordinates uniquely determines \(x,y\), as does the complementary pair. Tracing out either pair gives the maximally mixed state on the other.

Multiplication by \(\lambda\) has the single elementary divisor \(h^a\). Theorems 1 and 3 give both PLC indecomposability and indecomposability against arbitrary pure-state PLU factors. When \(a=1\), these are finite-field representatives, with one choice from each Frobenius orbit of degree exactly \(k\). Formula \eqref{eq:8} explains why the alternative parameter from the two-idempotent description is \((1+\lambda)^{-1}\). This invertible fractional transformation commutes with Frobenius and does not alter the count.

Let \(I_r\) count all monic irreducible binary polynomials of degree \(r\), including \(I_1=2\). The Frobenius orbit of a root of an irreducible of degree \(r\) has length exactly \(r\). The root lies in the field of size \(2^r\), while the polynomial whose roots form its orbit is fixed by Frobenius and therefore cannot have smaller degree than its minimal polynomial.

Thus such a polynomial divides \(z^{2^k}-z\) exactly when \(r\mid k\). The latter polynomial has derivative one and no repeated roots. Counting degrees gives

\[\fitmath{2^k=\sum_{r\mid k}r I_r.}\]

Möbius inversion gives the formula for \(I_r\) in \eqref{eq:23}. Every \(r\mid k\) with \(r\ge2\) contributes exactly one exponent \(a=k/r\) for each such \(h\). This proves the exact count.

The elements of \(\mathbb F_{2^k}\) of degree less than \(k\) lie in proper subfields. Their total number is bounded by

\[\fitmath{\sum_{r=1}^{\lfloor k/2\rfloor}2^r
<2^{\lfloor k/2\rfloor+1}.}\]

The same sum bounds the number of irreducibles contributed by proper divisors \(r\ge2\) of \(k\). Consequently

\[\fitmath{I_k=\frac{2^k+O(2^{k/2})}{k},\qquad
J_k=(1+o(1))\frac{2^k}{k}.}\]

For \(k=1\) there are no perfect states of this kind, and \(k=0\) gives only the tensor unit.

Allowing decomposable perfect stabilizer states, the generating function for all their labeled PLC classes, indexed by the number of qubits per party, is

\[\fitmath{\prod_{\substack{h\text{ monic irreducible}\\\deg h\ge2}}
\prod_{a\ge1}(1-u^{a\deg h})^{-1}.}\]

\subsection{The spectral input and its scope}

An ordinary spectral point \(\varphi_S\) on a finite location set \(S\) is monotone under local linear restriction, multiplicative under tensor products grouped at their locations, and additive under direct sums with a block decomposition at every location. It takes value zero on the zero tensor and one on nonzero simple tensors.

Theorems 1.1 and 5.3 of~\cite{geometry} give existence on full Euclidean flats and the shared-label normalization. On a finite location set of positive diameter, the price is

\[\fitmath{\begin{aligned}
H&=W(S)\log_2\varphi_S,\\
W(S)&=\sqrt{2\pi}\,
\mathbb E\max_{x\in S}g\cdot x,
\end{aligned}}\]

where \(g\) is a standard Gaussian vector in the ambient Euclidean space.

Compatibility means that, after merging colocated indices and adding one-dimensional factors at unused locations, enlarging the finite location set leaves \(H\) unchanged. It does not require the unnormalized spectral points \(\varphi_S\) to have the same value on different location sets. A nonzero tensor at a single location has price zero.

A full Euclidean flat here is an isometric copy of all of \(\mathbb R^D\), for \(D\ge1\). We use the following external result with precisely this domain requirement.

\textbf{Gaussian cut theorem~\cite{arithmetic}.} Let the scalar field be arbitrary. Let \(J\) be a nonempty finite index set, \(A_j\) finite abelian groups, and \(C\le\prod_{j\in J}A_j\) a subgroup. Write

\[\fitmath{T_C=\sum_{c\in C}\bigotimes_{j\in J}e_{c_j}.}\]

For every ordinary compatible spectral system on an entire Euclidean flat and every placement \(x_j\in\mathbb R^D\),

\[\fitmath{\begin{aligned}
H(T_C;x)
&=\frac{\sqrt{2\pi}}2\,
\mathbb E_{g\sim N(0,I_D)}
\int_{\mathbb R}\log_2 r_{T_C}(A_{g,u})\,du,\\
A_{g,u}&=\{j:g\cdot x_j>u\},
\end{aligned}}\tag{25}\label{eq:25}\]

where \(r_{T_C}(A)\) is the matrix rank over the scalar field of the flattening across \(A\mid J\setminus A\), with trivial cuts of rank one. Its rank is

\[\fitmath{r_{T_C}(A)=\frac{|\pi_A C|\,|\pi_{A^c}C|}{|C|}.}\tag{26}\label{eq:26}\]

The rank identity can also be checked directly. The nonzero rows of the flattening have supports that are cosets of \(\pi_{A^c}\ker(\pi_A|_C)\). Each has support size \(|C|/|\pi_AC|\). Two row supports are equal or disjoint, and together they cover \(\pi_{A^c}C\). Reordering rows and columns gives disjoint all-one blocks. Each has rank one over every field, and their number is \eqref{eq:26}.

All hypotheses of the Gaussian cut theorem apply to \eqref{eq:3} and \eqref{eq:24}. The tensor field is \(\mathbb C\), the alphabets are the finite abelian additive groups \(K^{w_i}\), the support is a subgroup, and the nonzero coefficients agree up to a common nonzero normalization scalar. PLC transformations and nonzero scalar multiplication are invertible local linear transformations, which preserve ordinary spectral values. Colocated indices are merged as required.

For any binary linear code, write \(r(A)=\dim_K\pi_A C\). Equation \eqref{eq:26} becomes

\[\fitmath{\log_2 r_{T_C}(A)=r(A)+r(A^c)-\dim C.}\tag{27}\label{eq:27}\]

While the individual binary projection ranks may depend on the chosen code representative of a stabilizer state, this combination does not: it is the logarithm of the complex flattening rank, which is invariant under invertible local transformations.

\result{Corollary}{1}{}The full-Euclidean ordinary spectral prices of every pure stabilizer state on at most four parties are given by \eqref{eq:25} applied to a phase-free binary code representative, with cut ranks from \eqref{eq:27}.

For the representatives \eqref{eq:24} at a fixed \(k\), all these prices agree. Explicitly, let \(u_i=g\cdot x_i\) and let \(u_{(1)}\le\cdots\le u_{(4)}\) be their sorted values. Then

\[\fitmath{\begin{aligned}
H(A_{h,a};x)
=\frac{k\sqrt{2\pi}}2\,
\mathbb E\big[
u_{(4)}+u_{(3)}-u_{(2)}-u_{(1)}
\big].
\end{aligned}}\tag{28}\label{eq:28}\]

\par\smallskip\noindent\emph{Proof.}\enspace The first assertion follows from \hyperlink{Theorem1}{Theorem~1} and the Gaussian cut theorem. For \eqref{eq:24},

\[\fitmath{\log_2 r_{A_{h,a}}(A)=k\min(|A|,4-|A|).}\]

The three intervals between successive sorted projections have integrands \(k,2k,k\) in \eqref{eq:25}; the integrand vanishes outside these intervals. Integrating gives \eqref{eq:28}. Ties cause no difficulty, and if all points coincide the price is zero.

The equality is pointwise for each ordinary compatible system on a full flat. It does not arise from interchanging a supremum and a product.

\subsection{What the cut formula does not imply}

The cut integral cannot be used as a spectral law for arbitrary tensors. On the line at locations \(0,1,2\), let \(U,V\) be binary bonds joining \(0,1\) and \(1,2\), respectively, with trivial factors at the unused endpoints. The cut integral gives price one for each. Since the location width is two, the corresponding normalized values would both be \(\sqrt2\).

The two interval cuts of \(U\oplus V\) both have rank three. Applying the same integration rule would give normalized value three instead of \(2\sqrt2\), violating direct-sum additivity.

Nor does equality of the full-Euclidean prices require four-party indecomposable examples. The three-party states

\[\fitmath{\mathrm{GHZ}_{123}^{\otimes2},\qquad
\mathrm{Bell}_{12}\otimes
\mathrm{Bell}_{23}\otimes
\mathrm{Bell}_{31}}\]

have two qubits per party and every nontrivial cut rank equal to four. They have the same prices by the code formula, but different indecomposable multisets. The perfect family adds the requirements of individual indecomposability, maximally mixed two-party marginals, and exponentially many inequivalent types.

\section{A dimension-independent filtering gap}

We now prove a uniform quantitative obstruction to product filtering. The proof does not use a spectral-product correlation theorem. It combines Pauli rounding with a stability estimate for multiplicative reweighting.

\subsection{Rounding local unitaries}

\result{Lemma}{11}{}Let \(\psi,\phi\) be four-party perfect stabilizer states of local dimension \(d=2^m\). If \(U=\bigotimes_iU_i\), with \(U_i\in U(d)\), satisfies

\[\fitmath{F=|\langle\phi|U|\psi\rangle|^2>1-2^{-12},}\]

then \(\psi\simeq_{\mathrm{PLC}}\phi\).

\par\smallskip\noindent\emph{Proof.}\enspace Choose any three parties and let \(\rho,\sigma\) be their reductions for \(U\psi,\phi\), respectively. Both are rank-\(d\) projections divided by \(d\), since their complementary single-party reductions are maximally mixed. Projecting the full source state onto the support of the target triple has probability at least \(F\). Thus

\[\fitmath{d\operatorname{Tr}(\rho\sigma)\ge F.}\tag{29}\label{eq:29}\]

On local matrices use the normalized Hilbert–Schmidt inner product and norm

\[\fitmath{\langle X,Y\rangle_d=d^{-1}\operatorname{Tr}(X^\dagger Y),
\qquad \|X\|_{2,d}^2=\langle X,X\rangle_d.}\]

The matrix \(O_i\) of conjugation by \(U_i\) in the Hermitian Pauli basis is real orthogonal, with entries

\[\fitmath{(O_i)_{ba}=\langle P_b,U_iP_aU_i^\dagger\rangle_d.}\]

Use \eqref{eq:14} for the two states, with primes for the target's signs and bijections. Taking the first position as the one under examination gives

\[\fitmath{\begin{aligned}
d\operatorname{Tr}(\rho\sigma)
=\frac1{d^2}\sum_{a,b}
&\epsilon_a\epsilon_b'
(O_1)_{ba}\\
{}\cdot{}&
(O_2)_{\sigma'(b),\sigma(a)}
(O_3)_{\pi'(b),\pi(a)}.
\end{aligned}}\]

For fixed \(a\), the other two columns, reordered by the target bijections, are unit vectors. Cauchy–Schwarz bounds the sum of the absolute values of their entrywise products by one. Using \eqref{eq:29}, and allowing each party to be the examined position of a triple, gives

\[\fitmath{F\le\frac1{d^2}\sum_a\max_b|(O_i)_{ba}|}\tag{30}\label{eq:30}\]

for every \(i\).

More than half the labels at each party must have maximum coefficient greater than \(1-2^{-11}\); otherwise the average in \eqref{eq:30} is at most \(1-2^{-12}\). For each such good label, the conjugated Pauli is at normalized Hilbert–Schmidt distance less than

\[\fitmath{\sqrt{2\cdot2^{-11}}=1/32}\]

from a signed Pauli.

Every binary label is the sum of two good labels. Indeed, the good set and any translate each contain more than half the group, so they intersect. The Pauli multiplication law, unitary invariance of the norm on both sides, and the triangle inequality show that every conjugated Pauli is within \(1/16\) of a phased Pauli.

The phases here are \(1,-1,\mathrm i,-\mathrm i\). A Hermitian unitary is at distance \(\sqrt2\) from a purely imaginary multiple of a Hermitian Pauli. The approximating phase must therefore be a real sign.

Write \(Q_a\) for the rounded representative. If

\[\fitmath{P_aP_b=\eta_{a,b}P_{a+b},}\]

then

\[\fitmath{\|Q_aQ_b-\eta_{a,b}Q_{a+b}\|_{2,d}<3/16.}\]

Distinct phased Paulis have minimum nonzero distance \(\sqrt2\). The displayed multiplication relation is consequently exact. Distinct original Pauli rays cannot round to the same ray, since their conjugates are orthogonal and the rounding error is less than \(1/16\).

Thus \(P_a\mapsto Q_a\) extends to a Pauli automorphism fixing the central phases. Its label map preserves addition and commutators, hence is symplectic. Lift this map to a Clifford as above. Its action differs from the rounded action by a sign character of the full label space, which can be corrected by Pauli conjugation. We obtain a local Clifford \(C_i\) implementing every rounded representative.

For a signed source stabilizer \(S_a\), the expectation of \(US_aU^\dagger\) in \(U\psi\) equals one. Replacing the state by \(\phi\) changes this expectation by at most \(2\sqrt{1-F}\).

Next replace the four local Pauli conjugates, one at a time, by their rounded representatives. For any local error matrix \(D\) and a unitary \(V\) on the other positions,

\[\fitmath{|\langle\phi|D\otimes V|\phi\rangle|
\le\|(D\otimes V)\phi\|
=\|D\|_{2,d},}\]

where the equality uses the maximally mixed local marginal of \(\phi\). Each replacement costs less than \(1/16\). The total error is less than

\[\fitmath{2\sqrt{1-F}+4/16<1.}\]

A Hermitian Pauli has expectation in \(\{0,1,-1\}\) on a stabilizer state, by \eqref{eq:1} and Pauli orthogonality. Every rounded signed stabilizer therefore has expectation exactly one in \(\phi\).

The rounded stabilizer group fixes \(\phi\) and has the same order as its stabilizer group. Hence \(\bigotimes_iC_i\) maps \(\psi\) to \(\phi\).

\subsection{Stability of multiplicative reweighting}

For probability distributions on a common finite set, write

\[\fitmath{h(p,q)=\|\sqrt p-\sqrt q\|_2.}\]

The following estimate uses only pairwise independence of the source and comparison distributions, not of the reweighted distribution.

\result{Lemma}{12}{}Let \(p,r\) be distributions on four finite coordinates. Suppose they have the same two-coordinate marginals, each equal to the product of its two one-coordinate marginals. For nonnegative functions \(w_i\) of the individual coordinates, define

\[\fitmath{q(x)=
\frac{p(x)\prod_iw_i(x_i)}
{\sum_y p(y)\prod_iw_i(y_i)},}\]

with positive denominator. If \(\delta=h(q,r)<2^{-16}\), then

\[\fitmath{h(p,q)\le13\delta.}\tag{31}\label{eq:31}\]

\par\smallskip\noindent\emph{Proof.}\enspace First suppose all weights are positive. Using natural logarithms, write

\[\fitmath{q=e^R p,\qquad R=c+\sum_{i=1}^4t_i,}\]

where \(t_i\) is \(\ln w_i\) minus a median under the common marginal of its coordinate.

For \(0\le\tau\le1\), set

\[\fitmath{v_i=\max(-1,\min(1,\tau t_i)),\qquad
S=\tau c+\sum_i v_i.}\]

The first and second moments of \(S\) agree under \(p,r\), since they depend only on the one- and two-coordinate marginals. Write

\[\fitmath{y=\|S\|_{L^2(p)}=\|S\|_{L^2(r)}.}\]

Each \(v_i\) has median zero and satisfies

\[\fitmath{(\mathbb Ev_i)^2\le\tfrac12\mathbb Ev_i^2.}\]

For example, when the mean is nonnegative, bound it above by \(\mathbb E(v_i)_+\) and use Cauchy–Schwarz with \(\Pr(v_i>0)\le1/2\). The negative-mean case is the same with signs reversed. Here expectations of coordinate functions and their pairs are common to \(p,r\).

Pairwise independence gives

\[\fitmath{y^2=(\mathbb ES)^2+\sum_i\operatorname{Var}(v_i).}\]

Using the median estimate and Cauchy–Schwarz for the four means, we obtain

\[\fitmath{\sum_i\mathbb Ev_i^2\le2y^2,\qquad
|\tau c|\le3y.}\tag{32}\label{eq:32}\]

Temporarily assume \(y\le2^{-11}\), so that \(|S|\le5\). Let \(D\) be the event that at least two of the \(|v_i|\) exceed \(1/8\). Pairwise independence, Markov's inequality, and \eqref{eq:32} give

\[\fitmath{\begin{aligned}
p(D),r(D)
&\le8^4\sum_{i<j}\mathbb Ev_i^2\,\mathbb Ev_j^2\\
&\le2\cdot8^4y^4.
\end{aligned}}\]

Also \(q(D)\le2r(D)+2\delta^2\), by applying the elementary squared-norm bound to \(\sqrt q=\sqrt r+(\sqrt q-\sqrt r)\) on \(D\). Thus

\[\fitmath{p(D)+q(D)\le6\cdot8^4y^4+2\delta^2.}\tag{33}\label{eq:33}\]

On \(D^c\), if no clipping occurs, \(S=\tau R\). If clipping occurs, just one summand can be clipped, and

\[\fitmath{|S|\ge1-3/8-3y>1/2.}\]

Restoring the clipped summand increases the absolute value in the direction of the sign of \(S\). In both cases \(S\) has the same sign as \(R\) when nonzero, and \(|S|\le|R|\). It follows that

\[\fitmath{(e^R-1)S\ge S^2/6}\tag{34}\label{eq:34}\]

on \(D^c\). On the positive half-line use \(e^R-1\ge R\). On the negative half-line use \(1-e^{-x}\ge x/(1+x)\), together with \(|R|\ge|S|\) and \(|S|\le5\).

On the other hand, \(\mathbb E_pS=\mathbb E_rS\), so

\[\fitmath{\begin{aligned}
|\mathbb E_qS-\mathbb E_pS|
&=|\mathbb E_qS-\mathbb E_rS|\\
&\le \|\sqrt q-\sqrt r\|_2
\|S(\sqrt q+\sqrt r)\|_2\\
&\le\delta(2y+5\delta).
\end{aligned}}\tag{35}\label{eq:35}\]

In the last line we used \(\|S\sqrt r\|_2=y\) and \(|S|\le5\).

Integrate \eqref{eq:34} over the good event. The missing contribution to the difference of expectations is at most \(5(p(D)+q(D))\), and the missing contribution from \(S^2/6\) is at most \(25p(D)/6\). Using \eqref{eq:33} and \eqref{eq:35},

\[\fitmath{\begin{aligned}
y^2/6
&\le2\delta y+5\delta^2
+5(p(D)+q(D))+\frac{25}{6}p(D)\\
&\le2\delta y+15\delta^2+39\cdot8^4y^4.
\end{aligned}}\]

Under our temporary assumption,

\[\fitmath{39\cdot8^4 y^2\le39/1024<1/24.}\]

Therefore \(y^2/8\le2\delta y+15\delta^2\), whose nonnegative solutions satisfy \(y\le22\delta\).

The function \(y(\tau)\) is continuous, with \(y(0)=0\). Since \(22\delta<2^{-11}\), there cannot be a first value of \(\tau\) at which \(y\) reaches \(2^{-11}\). We have proved throughout the interval that

\[\fitmath{y\le22\delta.}\tag{36}\label{eq:36}\]

Now take \(\tau=1\). On \(D^c\),

\[\fitmath{(e^{R/2}-1)^2\le2(e^R-1)S.}\tag{37}\label{eq:37}\]

If clipping occurred, this follows from \(|S|>1/2\), the sign agreement, and

\[\fitmath{\frac{|e^{R/2}-1|}{e^{R/2}+1}\le1.}\]

If no clipping occurred, use \(S=R\) and \(|\tanh(R/4)|\le|R|/4\). When \(R=0\) both sides vanish.

On the bad event the contribution to \(h(p,q)^2\) is at most \(p(D)+q(D)\). Completing the good-event expectation of \(2(e^R-1)S\) to a full expectation costs at most \(10(p(D)+q(D))\). Equations \eqref{eq:33}, \eqref{eq:35}, and \eqref{eq:37} yield

\[\fitmath{\begin{aligned}
h(p,q)^2
&\le2\delta(2y+5\delta)+11(p(D)+q(D))\\
&\le\left(120+\frac{66\cdot22^2}{1024}\right)\delta^2\\
&\le169\delta^2.
\end{aligned}}\]

The second line uses both \(y\le22\delta\) and \(y^2\le2^{-22}\).

For nonnegative weights that may vanish, replace each \(w_i\) by \(w_i+\epsilon\). The positive original denominator implies convergence of the normalized distributions as \(\epsilon\downarrow0\). The strict hypothesis \(\delta<2^{-16}\) persists for all sufficiently small \(\epsilon\), so the inequality passes to the limit.

\subsection{From filters to Clifford equivalence}

\result{Theorem}{6}{}Let \(\psi,\phi\) be four-party perfect stabilizer states of local dimension \(d=2^m\). Suppose complex linear maps \(F_i:\mathbb C^d\to\mathbb C^d\) give a nonzero output under \(F=\bigotimes_iF_i\). If

\[\fitmath{\frac{|\langle\phi,F\psi\rangle|^2}{\|F\psi\|^2}
>1-2^{-34},}\]

then \(\psi\simeq_{\mathrm{PLC}}\phi\).

\par\smallskip\noindent\emph{Proof.}\enspace Take polar decompositions \(F_i=U_iD_i\), with \(D_i\ge0\). For singular maps, extend the partial isometry in the polar decomposition to a unitary. Define

\[\fitmath{\chi=\frac{(\bigotimes_iD_i)\psi}
{\|(\bigotimes_iD_i)\psi\|},\qquad
\phi'=(\bigotimes_iU_i^\dagger)\phi,}\]

and choose the global phase of \(\phi'\) to make its inner product with \(\chi\) nonnegative.

Measure \(\psi,\chi,\phi'\) in local eigenbases of the \(D_i\), obtaining distributions \(p,q,r\), respectively. The states \(\psi,\phi'\) are perfect, so their two-coordinate marginals are the same uniform product distributions. The distribution \(q\) is obtained from \(p\) by multiplicative reweighting with the squared eigenvalues of the \(D_i\).

The positive filters preserve the phases of surviving amplitudes in these bases. Hence

\[\fitmath{\|\psi-\chi\|=h(p,q),\qquad
h(q,r)\le\|\chi-\phi'\|.}\]

Writing \(F_0\) for the squared fidelity in the hypothesis, we have

\[\fitmath{\|\chi-\phi'\|^2=2-2\sqrt{F_0}<2^{-33}.}\]

Thus \(\delta=h(q,r)<2^{-16}\). \hyperlink{Lemma12}{Lemma~12} implies

\[\fitmath{\begin{aligned}
\|\psi-\phi'\|
&\le h(p,q)+\|\chi-\phi'\|\\
&<14\cdot2^{-16}.
\end{aligned}}\]

In particular,

\[\fitmath{1-|\langle\psi,\phi'\rangle|^2
\le\|\psi-\phi'\|^2<2^{-12}.}\]

Since \(|\langle\psi,\phi'\rangle|=|\langle\phi|(\bigotimes_iU_i)|\psi\rangle|\), apply \hyperlink{Lemma11}{Lemma~11} to the original perfect stabilizer states and the unitaries \(U_i\). We do not need \(\phi'\) itself to be a stabilizer state.

\result{Corollary}{2}{}For \(k\ge2\), let \(\mathcal F_k\) contain one representative \eqref{eq:24} for every monic irreducible \(h\) of degree at least two and positive \(a\) with \(a\deg h=k\). Then

\[\fitmath{|\mathcal F_k|=J_k=2^{k-o(k)}.}\]

Every member is indecomposable under PLU into arbitrary pure states. All members have identical prices in every ordinary spectral system on every full Euclidean flat at any common placement.

For distinct \(A,B\in\mathcal F_k\), every \(t\ge1\), and every product of complex linear maps \(F_i:\mathbb C^{2^{kt}}\to\mathbb C^{2^{kt}}\) with nonzero output,

\[\fitmath{\frac{
\left|\left\langle B^{\otimes t},
(\bigotimes_iF_i)A^{\otimes t}\right\rangle\right|^2
}{
\|(\bigotimes_iF_i)A^{\otimes t}\|^2
}
\le1-2^{-34}.}\tag{38}\label{eq:38}\]

\par\smallskip\noindent\emph{Proof.}\enspace The count, indecomposability, and price equality follow from Theorems 3 and 5 and Corollary 1. By \hyperlink{Theorem1}{Theorem~1}, distinct single-factor types give distinct multisets after taking any common positive number of copies. Hence \(A^{\otimes t}\) and \(B^{\otimes t}\) are not PLC equivalent.

Both powers are still perfect four-party stabilizer states, now of local dimension \(2^{kt}\). The contrapositive of \hyperlink{Theorem6}{Theorem~6} gives \eqref{eq:38}.

The same reasoning proves the equal-copy-number gap for any two inequivalent perfect stabilizer states of the same dimensions, without requiring their individual indecomposability.

\section{Exact cancellation with a fixed auxiliary state}

For the rest of the paper a pure state may also denote its unit-trace rank-one projection. PLU equivalence of density matrices means conjugacy by a product of local unitaries.

\result{Theorem}{7}{}Let \(A,B\) be pure qubit stabilizer states on at most four parties. Assume that corresponding local dimensions and corresponding one-party support ranks are equal. The following conditions are equivalent.

\par\noindent 1. \(A\simeq_{\mathrm{PLC}}B\).
\par\noindent 2. There exists a fixed finite-dimensional density matrix \(C\) such that
\(A\otimes C\simeq_{\mathrm{PLU}}B\otimes C\).
\par\noindent 3. There exist a fixed finite-dimensional density matrix \(C\) and a sequence \(F_j=\bigotimes_iF_{i,j}\) of product linear maps, each giving nonzero output, such that

\[\fitmath{\frac{F_j(A\otimes C)F_j^\dagger}
{\operatorname{Tr}(F_j(A\otimes C)F_j^\dagger)}
\longrightarrow B\otimes C.}\tag{39}\label{eq:39}\]

The auxiliary spaces are arbitrary finite-dimensional spaces. The state \(C\) may be mixed and arbitrarily correlated across parties. Every local unitary or linear map acts on that party's combined system and auxiliary registers, with the same input and output space. In \eqref{eq:39}, \(C\) and its spaces do not depend on \(j\). Each operation is one product branch, may be singular, and has no prescribed lower bound on success probability. Convergence may be in trace norm or any fixed finite-dimensional matrix norm.

The existential quantifiers over \(C\) in conditions 2 and 3 can each be replaced by quantification over every fixed \(C\).

We first prove the exact implication from condition 2 to condition 1 for states with maximally mixed one-party reductions.

\subsection{Tree tests with a mixed auxiliary}

Restrict each auxiliary space to the support of its one-party reduction. Since the system states have full local support, the witnessing local unitary restricts to a unitary on the corresponding reduced spaces. We may therefore assume that the one-party reductions of \(C\) are positive definite.

Modify the operator-space tree tests for arbitrary density matrices as follows. Use general unital star algebras as local spaces. At a label-sum step, use the unital star algebra generated by the incoming algebras. After a projection and contraction step, replace the contraction space by the unital star algebra it generates.

For a stabilizer state with full local support, these modifications do not change the test, by \eqref{eq:10} and \eqref{eq:11}.

\result{Lemma}{13}{}Applied to \(A\otimes C\), the modified tree tests produce at each step the tensor product of the local algebras obtained by applying the test separately to \(A\) and \(C\). The squared Hilbert–Schmidt norms of projected tensors and the dimensions of the algebras are products of the respective quantities on the two sides, and are nonzero.

\par\smallskip\noindent\emph{Proof.}\enspace Intersections, orthogonal projections, and contraction spaces split by the arguments of Lemma 6. For unital star algebras \(A_j,B_j\), the algebra generated by all \(A_j\otimes B_j\) is the tensor product of the separately generated algebras: it contains \(A_j\otimes I\) and \(I\otimes B_j\) for every \(j\).

A contraction space need not contain the identity on the auxiliary side, so generating its algebra requires a separate argument. Suppose a contraction gives \(U\otimes V\), where \(U\) on the stabilizer side is already a unital star algebra. The auxiliary contraction space contains

\[\fitmath{b=\Pi_{\mathcal D}(C_i),}\]

where \(C_i\) is the auxiliary one-party reduction and \(\Pi_{\mathcal D}\) is the Hilbert–Schmidt projection onto the current local auxiliary algebra. To obtain \(b\), take traces at the other positions: projection onto a unital star algebra fixes the identity and is trace preserving.

The matrix \(b\) is positive definite. Indeed, orthogonal projection onto a unital star algebra preserves Hermiticity. If the projection of a positive matrix had a negative spectral subspace, its spectral projection would belong to the algebra. Pairing it by trace with the projected matrix would give a negative value, contrary to the nonnegative pairing with the original matrix. Applying this assertion to \(C_i-\epsilon I\) for some \(\epsilon>0\) with \(C_i\ge\epsilon I\) yields \(b\ge\epsilon I\).

The algebra generated by \(U\otimes V\) contains \(I\otimes V\), hence \(I\otimes b^{-1}\), since \(b^{-1}\) is a polynomial in \(b\). Multiplying by \(U\otimes b\) gives \(U\otimes I\). Consequently

\[\fitmath{\operatorname{alg}^*(U\otimes V)
=U\otimes\operatorname{alg}^*(V).}\]

This proves the product assertion at every step. Projected tensors retain trace one, so are nonzero. The claimed multiplicativity of dimensions and squared norms follows.

Apply the same rooted test tree in the same order to \(A\otimes C\) and \(B\otimes C\). PLU equivalence preserves the dimension and squared-norm data at every step. By \hyperlink{Lemma13}{Lemma~13} the common auxiliary factors are nonzero and can be canceled before taking logarithms. All the numerical data needed in \hyperlink{Lemma7}{Lemma~7} thus agree on \(A,B\), without assigning any binary label space to \(C\).

As in \hyperlink{Lemma9}{Lemma~9}, the nonzero-defect and chain multiplicities of \(A,B\) coincide. Absorb their matched physical components into the common auxiliary state. It remains to analyze

\[\fitmath{P_0\otimes C'\simeq_{\mathrm{PLU}}Q_0\otimes C',}\tag{40}\label{eq:40}\]

where \(P_0,Q_0\) are perfect stabilizer states of equal dimensions. If the perfect component is empty, the exact implication is already proved.

One cannot simply apply \hyperlink{Lemma10}{Lemma~10} to \eqref{eq:40} and assume that an arbitrary auxiliary state preserves the Pauli structure. We instead construct numerical tests that recover the required binary relations while allowing the auxiliary state to be completely arbitrary.

\subsection{Producing auxiliary spaces containing the identity}

For a four-party density matrix \(\rho\), let \(R_j(\rho)\), for \(j=3,4\), be the operator space on the first two parties obtained by contracting the \(j\)-th position of \(\rho_{12j}\) against arbitrary linear functionals. Extend the notation \(\mathcal P(U)\) to Pauli tensor spans on several positions.

For the perfect stabilizer state \(P_0\), equation \eqref{eq:14} gives

\[\fitmath{R_j(P_0)=\mathcal P(\operatorname{Gr}\sigma_j),}\]

where \(\sigma_j:S_1\to S_2\) is a binary linear isomorphism and \(\operatorname{Gr}\sigma_j\) denotes the relation \(y=\sigma_jx\). Identifying the center with \(S_1\oplus S_2\) by the first two projections,

\[\fitmath{\operatorname{Gr}\sigma_3=\ker f_4,\qquad
\operatorname{Gr}\sigma_4=\ker f_3.}\]

For an arbitrary auxiliary state, the corresponding contraction spaces need not contain the identity. The next construction ensures that auxiliary factors in all our tests are nonzero.

For the current total state \(\rho\), define the local unital star algebras

\[\fitmath{\begin{aligned}
\mathcal D_1(\rho)&=\{X:[X\otimes I,\rho_{12}]=0\},\\
\mathcal D_2(\rho)&=\{Y:[I\otimes Y,\rho_{12}]=0\}.
\end{aligned}}\]

Because the two-party reduction of a perfect state is scalar,

\[\fitmath{\mathcal D_i(P_0\otimes C')
=\operatorname{End}(\mathcal H_i^{P_0})
\otimes\mathcal D_i(C').}\tag{41}\label{eq:41}\]

This follows by expanding a local operator in matrix units on the perfect component and equating the auxiliary commutators of its coefficients.

Orthogonally project \(\rho_{12}\) onto \(\mathcal D_1\otimes\mathcal D_2\). The result is central in that algebra. Indeed, the original matrix commutes with the algebra's unitaries, and the orthogonal projection commutes with their conjugation actions.

Take minimal central projections \(e,f\) of the two local algebras and retain the pairs satisfying

\[\fitmath{\operatorname{Tr}(\rho_{12}(e\otimes f))>0.}\]

At least one pair is retained. The center of a tensor product of these finite-dimensional algebras is the tensor product of their centers, as can be checked by imposing commutation with each factor separately. Thus \(e\otimes f\) is a minimal central projection. The projected reduction on this block is a strictly positive scalar times its identity, with scalar

\[\fitmath{\frac{\operatorname{Tr}(\rho_{12}(e\otimes f))}
{\operatorname{Tr}(e\otimes f)}.}\]

Apply the same orthogonal projection and block compression to each \(R_j(\rho)\). This space contains \(\rho_{12}\), obtained by contraction with the trace, so the compressed space contains the block identity up to a nonzero scalar.

For \(\rho=P_0\otimes C'\), equation \eqref{eq:41} gives \(e=I_1^{P_0}\otimes e'\) and \(f=I_2^{P_0}\otimes f'\). The retained condition is precisely \(\operatorname{Tr}(C'_{12}(e'\otimes f'))>0\). The compressed contraction spaces have the form

\[\fitmath{\mathcal P(\operatorname{Gr}\sigma_j)
\otimes V_{j,e,f},
\qquad e'\otimes f'\in V_{j,e,f}.}\tag{42}\label{eq:42}\]

Indeed, contractions, orthogonal projections, and compression split across the perfect and auxiliary components. The auxiliary space is obtained by applying these operations to \(R_j(C')\); it contains the auxiliary block identity because \(R_j(C')\) contains \(C'_{12}\). We do not require \(V_{j,e,f}\) to be an algebra.

All these constructions are natural under PLU. The local unitaries may permute minimal central blocks, but they carry the set of retained pairs bijectively to its counterpart.

\subsection{Binary relation tests}

\result{Lemma}{14}{}If perfect stabilizer states \(P_0,Q_0\) of equal dimensions satisfy \eqref{eq:40} for an arbitrary fixed finite-dimensional density matrix \(C'\), then \(P_0\simeq_{\mathrm{PLC}}Q_0\).

\par\smallskip\noindent\emph{Proof.}\enspace Within a retained block pair we may use any finite number of copies of the local block algebras \(e\mathcal D_1,f\mathcal D_2\), always using the same pair. These are copies of operator spaces in an invariant construction, not physical copies of the state.

Allow the following operations:

\par\noindent\(\bullet\)\enspace Place either relation space \eqref{eq:42} on appropriate first-party and second-party coordinates.\par
\par\noindent\(\bullet\)\enspace Fill other coordinates with the scalar space or the entire corresponding block algebra.\par
\par\noindent\(\bullet\)\enspace Take tensor products, coordinate reorderings, and intersections.\par
\par\noindent\(\bullet\)\enspace Take the linear span of matrix products of two subspaces on common coordinates.\par

Every resulting space has the form

\[\fitmath{\mathcal P(U)\otimes V_{e,f},}\]

where \(U\) is a binary subspace of a sum of copies of \(S_1,S_2\), and \(V_{e,f}\) contains the tensor product of the corresponding auxiliary block identities. For intersections use the product-subspace identity in Lemma 6. For product spans, the Pauli labels give the sum of the two binary subspaces by \eqref{eq:10}, while the auxiliary side gives the span of its own matrix products. The identity-containing property passes through each operation.

For a fixed expression in these operations, sum the complex dimensions of its output over all retained block pairs. On \(P_0\otimes C'\) this gives

\[\fitmath{2^{\dim_K U}\sum_{e,f}\dim_{\mathbb C}V_{e,f}.}\tag{43}\label{eq:43}\]

The binary space \(U\) depends only on the two perfect-state relations and the expression, not on the block pair. The second factor depends only on the common auxiliary state and the expression, and is strictly positive. PLU equivalence preserves the sum, even when it permutes the blocks. Canceling the second factor shows that the corresponding binary relation dimensions agree for \(P_0,Q_0\).

We show that the allowed expressions recover the elementary divisors of a linear map determining the ordinary diagram.

In binary coordinates, eliminating one coordinate can be implemented by adding the subspace supported freely on that coordinate and then intersecting with the condition that this coordinate is zero. We retain the zero coordinate, so no quotient operation on the auxiliary spaces is required.

Take two first-party coordinates \(x,y\) and a second-party coordinate \(z\). Intersect \(z=\sigma_3x\) with \(z=\sigma_3y\) and eliminate \(z\). This constructs the equality relation \(x=y\). Using instead \(z=\sigma_4x=\sigma_3y\) constructs the graph of

\[\fitmath{T_0=\sigma_3^{-1}\sigma_4.}\]

Composition of relations is realized by sharing an intermediate coordinate, intersecting, and eliminating that coordinate. The addition relation \(z=x+y\) on three first-party coordinates is the sum of the two spaces

\[\fitmath{\{(x,0,x)\}+\{(0,y,y)\}.}\]

Each summand is available from the equality relation and a zero coordinate. To add two linear maps, place their graphs at a common input and distinct outputs, intersect with the addition relation on the outputs, and eliminate the intermediate coordinates.

The identity graph is already available, and the zero-map graph uses a free input and a zero output. Composition and addition therefore construct the graph of \(p(T_0)\) for every binary polynomial \(p\). Restrict its output to zero, with all other eliminated coordinates kept at zero. Equation \eqref{eq:43} proves equality of

\[\fitmath{\dim\ker p(T_0)}\]

for the two perfect states, for every \(p\in K[z]\).

For a monic irreducible \(h\), the integer

\[\fitmath{\frac{
\dim\ker h(T_0)^j-\dim\ker h(T_0)^{j-1}
}{\deg h}}\]

counts elementary divisors associated with \(h\) of exponent at least \(j\). Indeed, a block \(h^a\) contributes \(\deg h\min(a,j)\) to \(\dim\ker h(T_0)^j\), while blocks of other irreducibles contribute zero. Taking successive differences recovers all multiplicities. Thus the two operators \(T_0\) are similar.

Finally identify the entire center with \(S_1\oplus S_2\). The first two kernels are \(0\oplus S_2\) and \(S_1\oplus0\). The last two are \(\operatorname{Gr}\sigma_4\) and \(\operatorname{Gr}\sigma_3\). This \(T_0\) is a composition of graph relations, not the squared sum of idempotents in \eqref{eq:8}.

Use primes for the data of \(Q_0\). Choose an isomorphism \(A_0\) satisfying \(A_0T_0=T_0'A_0\), and put

\[\fitmath{B_0=\sigma_3'A_0\sigma_3^{-1}.}\]

The center isomorphism \(A_0\oplus B_0\) carries both axes and both graph relations to their specified counterparts. The kernel criterion induces an ordinary diagram isomorphism.

By \hyperlink{Theorem1}{Theorem~1} an ordinary isomorphism of these physical label diagrams implies PLC equivalence. This proves the lemma.

Combining Lemmas 13 and 14 proves condition 2 implies condition 1 of \hyperlink{Theorem7}{Theorem~7} for full local support. Notice that the proof used arbitrary mixed auxiliary states, rather than imposing stabilizer or perfect-state conditions on them.

\section{From filtering limits to exact cancellation}

We now prove the remaining implication in Theorem 7. The required projective gradient-flow principle is related to the negative-gradient and minimum-moment-norm results in~\cite{grs}. We give the finite-dimensional argument needed here, including the case of a nonzero minimum.

\subsection{A projective orbit lemma}

Let

\[\fitmath{\mathcal H=\bigotimes_i\mathbb C^{D_i},\qquad
K_0=\prod_i SU(D_i),\qquad
G_0=\prod_i SL(D_i,\mathbb C).}\]

One-dimensional factors have trivial groups. Projective orbit closures are taken in the usual complex projective topology. The projective distance may be given by the minimum Euclidean distance of unit representatives over global phases.

For an operator \(X\) at position \(i\), write \(X^{(i)}\) for its extension by the identities. For a unit vector \(v\), define

\[\fitmath{\begin{aligned}
M_i(v)&=\rho_i(v)-I/D_i,\\
M(v)&=\sum_i M_i(v)^{(i)},\\
\mathcal E(v)&=\sum_i\operatorname{Tr}M_i(v)^2.
\end{aligned}}\]

Then \(\mathcal E(v)=\langle v,M(v)v\rangle\). With horizontal tangent vectors and the Fubini–Study symplectic form \(2\operatorname{Im}\langle h,h'\rangle\), the compact action has moment map \((-\mathrm i M_i(v))_i\) using the negative-trace inner product on the Lie algebra. Indeed, for \(X_i\in\mathfrak{su}(D_i)\) and \(X=\sum_iX_i^{(i)}\), the differential of \(\mathrm i\langle v,Xv\rangle\) at a horizontal variation \(h\) is \(2\operatorname{Im}\langle Xv,h\rangle\).

Differentiating the reduced density matrices gives

\[\fitmath{d\mathcal E_v(h)=4\operatorname{Re}\langle M(v)v,h\rangle.}\]

Thus the following equation is the negative-gradient flow up to a constant time rescaling:

\[\fitmath{\dot v=-(M(v)-\mathcal E(v)I)v.}\tag{44}\label{eq:44}\]

Its right-hand side is smooth and horizontal on the unit sphere. The solution exists uniquely for all \(t\ge0\) and remains of unit norm. Put

\[\fitmath{r(v)=\|(M(v)-\mathcal E(v)I)v\|=\|\dot v\|.}\]

Along the flow,

\[\fitmath{\frac{d}{dt}\mathcal E(v(t))=-4r(v(t))^2.}\tag{45}\label{eq:45}\]

Every finite-time projective point belongs to the original \(G_0\)-orbit. In fact, integrate \(\dot g_i=-M_i(v(t))g_i\) from \(g_i(0)=I\). Tracelessness keeps the determinant equal to one. The vector \((\bigotimes_i g_i(t))v(0)\) differs from \(v(t)\) only by the nonzero scalar contributed by the scalar term in \eqref{eq:44}.

\result{Lemma}{15}{}The flow \eqref{eq:44} converges. Its limit minimizes \(\mathcal E\) on the original projective \(G_0\)-orbit closure, and every minimizer in that closure belongs to the same projective \(K_0\)-orbit.

\par\smallskip\noindent\emph{Proof.}\enspace We prove convergence with a uniform tail-length estimate, compare limits within one complex orbit, and then pass to its closure.

First choose local eigenbases of \(\rho_i(v)\), and write \(p_x=|v_x|^2\) in their product basis. Use the finite weight set and its mean

\[\fitmath{\alpha_x=(e_{x_i}-D_i^{-1}\mathbf1)_i,\qquad
\lambda=\sum_xp_x\alpha_x.}\]

Since the \(M_i(v)\) are diagonal in these bases,

\[\fitmath{\begin{aligned}
\mathcal E&=\|\lambda\|^2,\\
r^2&=\sum_xp_x
\big(\langle\lambda,\alpha_x\rangle-\|\lambda\|^2\big)^2.
\end{aligned}}\tag{46}\label{eq:46}\]

For sufficiently small \(r>0\), put \(\eta=r^{2/3}\) and \(I=\{x:p_x\ge\eta\}\). This set is nonempty, and the total mass outside it is \(O(\eta)\). All constants in this argument depend only on the fixed local dimensions.

Let \(b\) be the orthogonal projection of zero onto the affine hull of \(\{\alpha_x:x\in I\}\). For \(x,y\in I\), \eqref{eq:46} gives

\[\fitmath{|\langle\lambda,\alpha_x-\alpha_y\rangle|
\le2r/\sqrt\eta=2\eta.}\]

The differences belong to a fixed finite set. For each possible difference space choose a basis from that set; the finitely many inverse Gram matrices have bounded norms. Thus the projection of \(\lambda\) onto the span of these differences has norm \(O(\eta)\).

Removing the probability outside \(I\) and renormalizing changes the mean by \(O(\eta)\). It follows that \(\lambda\) is within \(O(\eta)\) of the affine hull. Combining this with the difference-space bound gives

\[\fitmath{\|\lambda-b\|=O(\eta).}\]

For \(x\in I\) we have \(\langle b,\alpha_x-b\rangle=0\). Consequently,

\[\fitmath{\begin{aligned}
|\langle b,\lambda-b\rangle|
&\le\sum_{x\notin I}p_x
|\langle b,\alpha_x-b\rangle|\\
&\le O(\sqrt\eta\, r)+O(\eta^2)
=O(r^{4/3}).
\end{aligned}}\]

For the second inequality, replacing \(b\) by \(\lambda\) in each inner product incurs \(O(\eta)\) error per term, weighted by total mass \(O(\eta)\). The remaining sum is bounded by Cauchy–Schwarz using \eqref{eq:46}. Together with the squared bound on \(\lambda-b\), this yields

\[\fitmath{|\mathcal E-\|b\|^2|=O(r^{4/3}).}\tag{47}\label{eq:47}\]

At \(r=0\), take \(I\) to be the whole positive-probability support. Equation \eqref{eq:46} then gives \(\lambda=b\) directly.

The possible values of \(\|b\|^2\) form a finite set, since the weight set is finite. Equation \eqref{eq:45} shows that the energy decreases to a limit \(a\), with \(r\to0\) along a sequence of times. Thus \(a\) belongs to that finite set.

By \eqref{eq:47} and separation of the finitely many values, in a sufficiently small energy neighborhood of \(a\) there is a constant \(c_0>0\) such that

\[\fitmath{r\ge c_0|\mathcal E-a|^{3/4}.}\tag{48}\label{eq:48}\]

For \(r\) bounded away from zero one obtains the same inequality by reducing \(c_0\). The neighborhood and constant are uniform for the specified limit energy and local dimensions.

For a trajectory with limit energy \(a\), once its energy is in this neighborhood and above \(a\), equations \eqref{eq:45} and \eqref{eq:48} give

\[\fitmath{\frac{d}{dt}(\mathcal E-a)^{1/4}
=-\frac{r^2}{(\mathcal E-a)^{3/4}}
\le-c_0r.}\]

If its energy reaches \(a\), it must thereafter be stationary. Otherwise integration shows that the remaining path length is at most

\[\fitmath{c_0^{-1}(\mathcal E-a)^{1/4}.}\tag{49}\label{eq:49}\]

This proves convergence of the unit-vector flow and the required uniform tail bound.

Next consider two flows \(v(t),w(t)\) whose initial projective points are in the same \(G_0\)-orbit. Choose \(g_i(0)\in SL(D_i,\mathbb C)\) realizing this initial projective relation. Let \(V_i(t),W_i(t)\) be their respective local flow lifts from the identity. Set \(g_i(t)=W_i(t)g_i(0)V_i(t)^{-1}\). Then

\[\fitmath{\begin{aligned}
[w(t)]&=[(\bigotimes_i g_i(t))v(t)],\\
\dot g_i&=-M_i(w)g_i+g_iM_i(v).
\end{aligned}}\]

Use the polar decompositions \(g_i=k_i e^{H_i}\), with \(k_i\) special unitary and \(H_i\) traceless Hermitian. Define

\[\fitmath{\mathcal L(t)=\sum_i\operatorname{Tr}H_i^2,\qquad
H=\sum_iH_i^{(i)},\qquad
\widetilde w=(\bigotimes_i k_i^\dagger)w.}\]

Projectively, \([\widetilde w]=[e^H v]\). Write \(P_i=g_i^\dagger g_i\), so \(H_i=\tfrac12\log P_i\). Differentiation of the trace function gives

\[\fitmath{\begin{aligned}
\dot{\mathcal L}
&=\sum_i\operatorname{Tr}(H_iP_i^{-1}\dot P_i)\\
&=2\big(\langle v,Hv\rangle-
\langle\widetilde w,H\widetilde w\rangle\big).
\end{aligned}}\tag{50}\label{eq:50}\]

For the first equality, at a fixed time one can rescale \(P_i\) by a positive constant so that the logarithmic power series converges in a neighborhood of that time, and use trace cyclicity in termwise differentiation. For the second equality, substitute

\[\fitmath{\dot P_i=-2g_i^\dagger M_i(w)g_i+
M_i(v)P_i+P_iM_i(v)}\]

and use

\[\fitmath{g_iH_iP_i^{-1}g_i^\dagger=k_iH_i k_i^\dagger,
\qquad \operatorname{Tr}H_i=0.}\]

For fixed \(H,v\), the expectation of \(H\) along \(e^{sH}v/\|e^{sH}v\|\) has derivative twice its variance. Thus \eqref{eq:50} is nonpositive, with equality exactly when \(v\) is an eigenvector of \(H\).

It follows that \(\mathcal L\) is nonincreasing, all the \(H_i\) are bounded, and along a sequence of times tending to infinity we have \(\dot{\mathcal L}\to0\). Pass to a subsequence along which the \(H_i,k_i\) converge. We already know both state trajectories converge. At the limit, equality in \eqref{eq:50} forces \(v_\infty\) to be an eigenvector of the limiting \(H\). Consequently

\[\fitmath{[w_\infty]=[k_\infty v_\infty]}\]

for a product \(k_\infty\) of special unitaries. All trajectories starting in the same complex orbit thus have limits in a common compact-group orbit, with the same energy.

Finally, let \(a\) be the limit energy of the original trajectory. The preceding comparison and monotonicity imply \(\mathcal E\ge a\) throughout the original \(G_0\)-orbit, and by continuity throughout its closure. The flow limit belongs to that closure and attains \(a\).

If \(y\) is any other point of the closure with energy \(a\), choose points \(y_j\) of the original orbit converging projectively to \(y\). Their flow limits all belong to the same compact-group orbit and have energy \(a\). For sufficiently large \(j\), the energy of \(y_j\) is already in the common neighborhood of \eqref{eq:48} and stays there by monotonicity. The tail estimate \eqref{eq:49} gives

\[\fitmath{\operatorname{dist}(y_j,K_0[v_\infty])
\le c_0^{-1}(\mathcal E(y_j)-a)^{1/4}
\longrightarrow0.}\]

A projective compact-group orbit is closed, so \(y\) belongs to the same orbit. This completes the proof.

In particular, this argument does not assume that an auxiliary state can be scaled to have maximally mixed local marginals, or that the minimum energy is zero.

\subsection{Purification and a common flow}

\par\smallskip\noindent\emph{Proof of Theorem 7.}\enspace First assume the system states have maximally mixed one-party marginals. The implication from condition 1 to condition 2 holds by appending the identity operation on any auxiliary state. Condition 2 implies condition 3 by using the witnessing unitary as a constant sequence. We proved condition 2 implies condition 1 in the preceding section.

Assume \eqref{eq:39}. Choose a finite-dimensional purification \(c\) of \(C\), treating the purifying environment as one additional position. Use \(a,b\) for unit-vector representatives of \(A,B\).

Apply the product filters to \(a\otimes c\), with identity on the environment, and normalize the nonzero outputs. Compactness of the unit sphere gives a convergent subsequence. Its limit has pure system marginal \(B\), so the limit vector must be \(b\otimes c'\). The state \(c'\) purifies the same \(C\) as \(c\), because the joint system-auxiliary density matrices converge to \(B\otimes C\). By the Schmidt decomposition an environment unitary carries \(c'\) to \(c\).

Each singular local matrix giving a nonzero overall output can be approximated by invertible local matrices, and projectivization is continuous at nonzero vectors. Thus every filtered projective point lies in the closure of the invertible local orbit of the purified source, as does its subsequential limit. The closure is invariant under the environment unitary. We obtain

\[\fitmath{[b\otimes c]\in\overline{G_0[a\otimes c]}.}\tag{51}\label{eq:51}\]

Here \(G_0\) uses the combined system and auxiliary local spaces and the additional environment. The projective orbits of the general and special linear groups coincide, since determinant roots can be absorbed into scalar factors.

Write \(d_i\) for the system local dimensions and \(e_i\) for the auxiliary local dimensions, with \(d_i=1\) at the environment position. For a unit vector \(z\) in the purified auxiliary space,

\[\fitmath{M_i(a\otimes z)=
\frac{I_{d_i}}{d_i}\otimes
\big(\rho_i(z)-I_{e_i}/e_i\big).}\tag{52}\label{eq:52}\]

The right-hand side of \eqref{eq:44} at \(a\otimes z\) therefore has the form \(a\) tensored with a vector depending only on \(z,d_i,e_i\). More precisely, the local generators on the auxiliary positions are

\[\fitmath{\frac1{d_i}\big(\rho_i(z)-I_{e_i}/e_i\big),}\]

and the energy is

\[\fitmath{\mathcal E(a\otimes z)=
\sum_i\frac1{d_i}
\|\rho_i(z)-I_{e_i}/e_i\|_{\mathrm{HS}}^2.}\]

The same equations hold with \(b\) in place of \(a\), since the system marginals and the local dimensions agree.

By uniqueness of solutions, the two flows starting from \(a\otimes c\) and \(b\otimes c\) have the form

\[\fitmath{a\otimes z(t),\qquad b\otimes z(t),}\]

with the very same unit auxiliary vector \(z(t)\) and \(z(0)=c\). Convergence from \hyperlink{Lemma15}{Lemma~15}, followed by contraction against the fixed system vector \(a\), gives \(z(t)\to z_\infty\). The two limits have the same energy by \eqref{eq:52}.

By \eqref{eq:51}, every finite-time point of the second projective flow and its limit remain in the first orbit closure. \hyperlink{Lemma15}{Lemma~15} says that the two limits, having the same minimum energy, belong to the same compact-group orbit. Thus

\[\fitmath{[a\otimes z_\infty]\simeq_{K_0}[b\otimes z_\infty].}\]

Trace out the environment. If \(C_\infty\) is the auxiliary marginal of \(z_\infty\), we have an exact equivalence

\[\fitmath{A\otimes C_\infty\simeq_{\mathrm{PLU}}B\otimes C_\infty.}\]

This auxiliary state need not be \(C\), and its local ranks need not coincide with the original auxiliary ranks. The exact cancellation proof applies to this new common auxiliary state, yielding \(A\simeq_{\mathrm{PLC}}B\).

It remains to handle local pure qubits. Equal corresponding dimensions and one-party support ranks give equal corresponding \(\ell_i\) by \eqref{eq:1}. Use PLC operations to put the support of each state in its standard form. Let \(V_{A,i},V_{B,i}\) be the resulting local support isometries from the reduced systems into the original ones.

In \eqref{eq:39}, replace the maps by

\[\fitmath{(V_{B,i}^\dagger\otimes I)
F_{i,j}
(V_{A,i}\otimes I).}\]

The input restriction loses no support. The relative trace retained by projecting the normalized output onto the target supports tends to one, since those outputs converge to the target. Discarding any initial zero compressed outputs and renormalizing therefore preserves convergence to the corresponding target on the supports.

The reduced systems have matching dimensions and maximally mixed local marginals. Apply the full-support result and restore the pure qubits. This proves condition 3 implies condition 1 in general.

Finally, condition 1 allows appending the identity on every fixed \(C\), proving the assertion about the auxiliary quantifiers.

\subsection{The boundaries of catalytic cancellation}

If only the corresponding support ranks agree but the original local dimensions differ, the support restriction gives a conclusion about the states on their supports, not PLC equivalence on the original systems. When the target has smaller local rank, filters can lower ranks, and the same universal equivalence assertion is unavailable.

For distinct members \(A,B\) of \hyperlink{Corollary2}{Corollary~2} and every fixed positive \(t\), \hyperlink{Theorem7}{Theorem~7} implies that for each fixed finite-dimensional \(C\) the trace-distance infimum between normalized nonzero product-filter outputs from \(A^{\otimes t}\otimes C\) and the target \(B^{\otimes t}\otimes C\) is strictly positive. Otherwise one could choose a sequence satisfying \eqref{eq:39}. This positive distance may depend on \(A,B,t,C\); trace distance here is half the trace norm.

The requirement that the auxiliary state be fixed cannot be replaced by a fixed bound on its dimension. To see this, take each local auxiliary space to be

\[\fitmath{\mathbb C|\perp\rangle\oplus\mathcal H_i,}\]

where the blank vector is orthogonal to a copy of the system space. Let \(B_{\mathrm{aux}}\) be the target on the second auxiliary blocks. For \(0<\epsilon<1\), put

\[\fitmath{\begin{aligned}
C_\epsilon={}&
(1-\epsilon)|\perp,\ldots,\perp\rangle
\langle\perp,\ldots,\perp|\\
&+\epsilon B_{\mathrm{aux}}.
\end{aligned}}\]

Choose a product basis coordinate \(|x_1,\ldots,x_p\rangle\) having nonzero overlap with the source vector \(a\). At party \(i\), annihilate the input block with a blank auxiliary register. On the second block apply the local map

\[\fitmath{|s\rangle\otimes|y\rangle
\longmapsto
\langle x_i|s\rangle\,|y\rangle\otimes|\perp\rangle.}\]

The normalized joint output is exactly

\[\fitmath{B\otimes|\perp,\ldots,\perp\rangle
\langle\perp,\ldots,\perp|.}\]

Its trace distance from \(B\otimes C_\epsilon\) is \(\epsilon\), and the success probability is \(\epsilon\) times a fixed positive constant. The auxiliary dimensions have not changed, but the auxiliary state has.

Exact PLU catalytic equivalence itself forces matching one-party support ranks: the corresponding marginal ranks on the two sides contain the same positive integer factor \(\operatorname{rank}C_i\), which cancels. Thus \hyperlink{Theorem7}{Theorem~7} also covers exact PLU catalysis in the presence of local pure qubits. Together with \hyperlink{Theorem4}{Theorem~4}, this makes five the smallest party count for nontrivial exact PLU catalysis between pure qubit stabilizer states.

\section{Examples and comparison with finite classifications}

\subsection{Counts through ten qubits}

\hyperlink{Theorem1}{Theorem~1} gives, at total qubit counts \(N=2,\ldots,10\), respectively,

\[\fitmath{6,\ 4,\ 4,\ 4,\ 6,\ 4,\ 5,\ 4,\ 6}\]

labeled indecomposable types, allowing all distributions among the four labeled parties, including absent parties. The 43 types comprise 18 positive-defect types, 24 chain types, and one irreducible-power type. The four single-party pure qubits are excluded from this count.

If party renaming is used only to compare with the finite classification of~\cite{ekk}, there are twelve orbits. The four exceptional-party choices of a defect-one type form one orbit. At each chain length, the three complementary support classes or the six larger pairs also form a single orbit. In this size range there is only one irreducible-power parameter.

The accompanying verification program starts from the edge lists of the twelve representatives in Figure~4 of~\cite{ekk}. For each of the \(12\cdot 24=288\) choices of representative and party permutation it solves for an isomorphism to a listed diagram or its dual, checks the resulting maps on bases, and tests that the twelve orbits partition the 43 types. These finite checks are independent of the general proofs.

\subsection{From bipartite graph states to the list}

For a bipartite graph with color classes of sizes \(a,b\) and bipartite adjacency matrix \(M\), the graph state has expansion

\[\fitmath{2^{-(a+b)/2}\sum_{x,y}
(-1)^{x^{\mathsf T}My}|x,y\rangle.}\]

Applying Hadamard gates to the second color class and using

\[\fitmath{\sum_y(-1)^{y^{\mathsf T}(M^{\mathsf T}x+z)}
=2^b\mathbf1_{z=M^{\mathsf T}x}}\]

gives the phase-free code state

\[\fitmath{2^{-a/2}\sum_x|x,M^{\mathsf T}x\rangle.}\tag{53}\label{eq:53}\]

The bipartite coloring need not agree with the party grouping.

For the path representatives of~\cite{ekk}, number the vertices \(0,\ldots,N-1\) in path order and assign vertex \(j\) to party \(1+(j\bmod4)\). Apply Hadamard gates at odd-numbered vertices. Let the inputs on even vertices \(2(j-1)\) be \(x_j\).

When \(N=2m-1\), the resulting four arms are precisely the defect-one construction in Lemma 8. When \(N=2m\), the last difference coordinate \(x_m+x_{m+1}=x_m\), with \(x_{m+1}=0\), is added to the second arm for odd \(m\) and to the fourth arm for even \(m\).

For even \(N\), use the pair order \(13|24\) and retain the original index order within the pairs. The second pair of joint coordinates is \((I+S)x\), with \((Sx)_j=x_{j+1}\). If \(E\) is the projection onto odd indices, the second idempotent is

\[\fitmath{F=(I+S)^{-1}E(I+S).}\]

Since the shift exchanges parity, \(ES+SE=S\), and

\[\fitmath{E+F=S(I+S)^{-1}.}\]

Thus \(Q(I+Q)^{-1}=S\), which in the reversed basis \(e_m,\ldots,e_1\) is exactly the single-chain normal form. This identifies the even paths as homogeneous chains and the odd paths as defect-one factors, for every length.

The four-vertex star becomes

\[\fitmath{2^{-1/2}(|0000\rangle+|1111\rangle)}\]

after applying Hadamard gates to its leaves. Its one-dimensional repetition code has defect minus two, and dualizing gives the first defect-two type.

The two additional eight-qubit graphs of~\cite{ekk} have vertices \(0,\ldots,7\), with vertex \(j\) assigned to party \(1+\lfloor j/2\rfloor\). For the middle graph the edges are

\[\fitmath{\begin{aligned}
&(0,2),(0,3),(1,2),(0,6),(1,7),\\
&(3,5),(2,4),(4,6),(5,7).
\end{aligned}}\]

Apply Hadamard gates to vertices \(2,3,6,7\). With inputs \(a,b,c,d\) on \(0,1,4,5\), respectively, \eqref{eq:53} gives the four arms

\[\fitmath{(a,b),\quad(a+b+c,a+d),\quad(c,d),\quad(a+c,b+d).}\]

Writing \(x=(a,b)^{\mathsf T}\), \(y=(c,d)^{\mathsf T}\), these are \(x,Dx+y,y,x+y\), where

\[\fitmath{D=\begin{pmatrix}1&1\\1&0\end{pmatrix},
\qquad D^2+D+I=0.}\]

Both \(D\) and \(I+D\) are invertible. Set \(x'=Dx\) and \(y'=Dx+y\). The third arm is \(x'+y'\), and the fourth is \(Dx'+y'\). Basis changes by \(D,D^{-1}\) at the first and fourth endpoints give \eqref{eq:7} with parameter \(D^{-1}\). Its elementary divisor is \(z^2+z+1\), identifying the eight-qubit indecomposable perfect factor.

For the right graph the edges are

\[\fitmath{\begin{aligned}
&(0,7),(1,5),(3,7),(3,5),\\
&(2,4),(2,6),(4,7).
\end{aligned}}\]

Apply Hadamard gates to vertices \(2,5,7\), and let \(a,b,c,d,e\) be the inputs at \(0,1,3,4,6\). The arms are

\[\fitmath{(a,b),\quad(d+e,c),\quad(d,b+c),\quad(e,a+c+d).}\]

The center dimension is five and the endpoint dimensions sum to eight, so the defect is two. To check indecomposability, regard \(a,b,c,d,e\) as a dual center basis. Transposes of center endomorphisms preserve the row spaces

\[\fitmath{\begin{aligned}
U_1&=\langle a,b\rangle,&
U_2&=\langle d+e,c\rangle,\\
U_3&=\langle d,b+c\rangle,&
U_4&=\langle e,a+c+d\rangle.
\end{aligned}}\]

Write the coordinate images as \(a',b',c',d',e'\). Comparing coefficients in \(b'\in U_1\), \(c'\in U_2\), and \(b'+c'\in U_3\) gives \(b'=\lambda b,c'=\lambda c\). Similarly, \(d'\in U_3\), \(e'\in U_4\), and \(d'+e'\in U_2\) give \(d'=\nu d,e'=\nu e\). Finally \(a'\in U_1\) and \(a'+c'+d'\in U_4\) force \(a'=\lambda a\) and \(\lambda=\nu\). Only scalar endomorphisms remain. This is the eight-qubit defect-two type.

The nine paths, the four-vertex star, and these two further eight-vertex graphs give exactly the twelve orbits under party renaming through ten qubits.

\subsection{The first distinct perfect parameters}

For \(k=2,3,4,5,6\), equation \eqref{eq:23} gives respectively

\[\fitmath{J_k=1,\ 2,\ 4,\ 6,\ 12.}\]

For each of these five values of \(k\), the verification program constructs every modulus \(h^a\) of degree \(k\) with \(h\) irreducible of degree at least two. It checks the six pair projections, tests isomorphism to the dual, enumerates the idempotents of the ordinary endomorphism ring, and checks that the morphism spaces between distinct parameters vanish.

At \(k=3\), the two representatives come from

\[\fitmath{h_1=z^3+z+1,\qquad h_2=z^3+z^2+1.}\]

Both have no binary root and hence are irreducible. Their multiplication operators have distinct minimal polynomials, so the labeled PLC classes differ. Both states have one-party cut ranks eight and two-party cut ranks sixty-four. They have identical prices \eqref{eq:28}, but the squared fidelity of every nonzero equal-copy-number product-filter output toward the other state is bounded by \eqref{eq:38}.

At \(k=4\), the three degree-four irreducibles are not the whole answer. The additional parameter is

\[\fitmath{(z^2+z+1)^2=z^4+z^2+1.}\]

This represents a single squared elementary divisor, not a direct sum of two degree-two blocks. The ordinary code diagram of the former has endomorphism ring

\[\fitmath{K[z]/((z^2+z+1)^2),}\]

a local ring, by the intertwining condition for \eqref{eq:7}. The latter has a nontrivial projection onto its first block. The comparison concerns the ordinary diagram \(X\), not the doubled physical label diagram \(\mathbb H(X)\).

These examples exhibit two distinct losses of information. Nonuniqueness of a single PLC class's indecomposable multiset first occurs at five parties. Failure of ordinary Euclidean spectral prices to determine that multiset occurs earlier. For four-party perfect states, even restricting to individual indecomposables with identical maximally mixed two-party marginals leaves exponentially many types invisible to all the specified prices, and equal-copy-number product filtering cannot asymptotically remove the distinction.
\section*{Use of generative AI}
\phantomsection\addcontentsline{toc}{section}{Use of generative AI}
Zibo Diao organized the automated investigation. OpenAI Codex developed
the mathematical arguments, wrote the finite verification program, and
prepared the manuscript. Google Gemini and Anthropic Claude critiqued
the underlying mathematical draft. Codex evaluated their comments.
The finite computations check examples only. The mathematical arguments
and the literature comparison await independent human verification.
\phantomsection
\end{document}